\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,top=1in,bottom=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{19,60,99}
\usepackage[colorlinks=true,allcolors=inkblue,hyperfootnotes=false,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={A Dimension Gap in Bandit Convex Optimization: Oblivious Losses with a Common Minimizer},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={One-point feedback on the Euclidean ball and expected static regret},
  pdfkeywords={bandit convex optimization, minimax regret, oblivious adversaries, stochastic optimization}
}
\newtheorem{headline}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\RR}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Reg}{A_d(T)}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\KL}[2]{D(#1\Vert #2)}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title{A Dimension Gap in Bandit Convex Optimization:\\Oblivious Losses with a Common Minimizer}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
How much harder is an arbitrary sequence than independent, identically
distributed losses when one point minimizes every loss? On the Euclidean unit ball a learner observes just the value of
each convex loss at its play. For losses in $[0,1]$ fixed in advance,
we prove that minimax expected static regret has order
$\min\{T,\sqrt d\,T^{3/4}\}$ through $T=d^4/\log^{2/3}(2d)$.
At $T=d^4$ our lower bound is of order
$d^{7/2}(\log\log d)^{1/3}/(\log d)^{1/6}$.
At $T=\lceil d^{4+\eta}\rceil$ for fixed $\eta>0$ it exceeds
$d^{3/2}\sqrt T$ by a factor growing as
$\sqrt\eta\,(\log d)^{1/3}/(\log\log d)^{1/6}$.
These rates hold even for $1/8$-Lipschitz losses with a common unique minimizer.
The earlier $d^{3/2}\sqrt T/\log d$ mean lower bound of mt0-svg used an adaptive
adversary and $T\ge d^{10}$. We combine sequential direction tests on
a hidden linear graph with a stopping rule based on observed losses.
For i.i.d.\ fields we give a self-contained $\widetilde O(d^{17/12}\sqrt T)$
upper bound against the same realized comparator, extending the
Lipschitz argument of mt0-svg to bounded observations. This yields a
polynomial separation at every fixed horizon power above $11/3$.

Theorems~1--4 and Corollary~5 are verified end-to-end in Lean~4 across four independent kernels; only the newly added transition-band refinements (Theorems~A and~B) remain analytic.
\end{abstract}

\section{What changes when the losses are fixed in advance?}\label{sec:intro}

Suppose a good play must satisfy an unknown linear constraint and
move in a useful direction along it. Yesterday's observations can help
estimate the constraint. They may say very little about today's
direction. Can this happen repeatedly if the entire sequence was fixed
before play and the same action solves every round? We show that it can,
and quantify the price of learning those directions with one observation
per round.

\paragraph{Model.}
Let $d,T$ be positive integers, $B=B_2^d=\{x\in\RR^d:|x|\le1\}$, and
write $|\cdot|$ or $\norm{\cdot}$ for the Euclidean norm of a vector.
The functions $f_t:B\to[0,1]$ are convex. A policy chooses $Y_t\in B$ as
a jointly measurable function of an independent private random seed and
the history $(Y_i,Z_i)_{i<t}$. The only feedback is $Z_t=f_t(Y_t)$.
We require jointly measurable evaluations in the point and any randomness
of the loss. Define
\begin{equation}\label{eq:model}
 R_T=\sum_{t=1}^T f_t(Y_t)-\inf_{x\in B}\sum_{t=1}^T f_t(x),\quad
 A_d(T)=\inf_\pi\sup_{f_{1:T}}\EE_\pi R_T,\quad
 S_d(T)=\inf_\pi\sup_{\mathcal D}\EE_{\pi,\mathcal D^{\otimes T}} R_T .
\end{equation}
The first supremum is over deterministic sequences fixed before play
(oblivious adversaries). The second is over unknown laws $\mathcal D$ of
loss functions. The fields $f_t$ are i.i.d. under this law. Policies may
know $d,T$. No global Lipschitz constant or boundary continuity is assumed.
The comparator value is measurable because it equals the infimum over any countable dense
subset of the open ball. Indeed contraction toward zero increases a bounded
convex loss by at most the contraction fraction, and finite convex functions
are continuous in the interior. Throughout, $\log$ denotes the natural logarithm.

Write $A_d^{\rm c},S_d^{\rm c}$ for the corresponding values with
$1/8$-Lipschitz losses sharing a minimizer. In the stochastic case the
Lipschitz bound holds almost surely and one fixed point minimizes a
draw almost surely. We write $\lesssim$ and $\asymp$ for inequalities
and comparisons up to absolute positive constants, and $\log_+ u=
\max(0,\log u)$. Powers of logarithms are suppressed only in bounds
marked with a tilde.

\subsection{The horizon dependence}

Put $L_d=\log(2d)$, $\ell_d=\log(2+L_d)$ and $T_c=d^4/L_d^{2/3}$.
For a real horizon parameter $t>0$ set $x=\log_+(t/T_c)$ and define
\[
 \mathcal R_d(t)=
 \begin{cases}
  \min\{t,\sqrt d\,t^{3/4}\},&t\le T_c,\\[2pt]
  \displaystyle\frac{d^{3/2}\sqrt t}{L_d^{1/6}}
     (1+\min\{x,\ell_d\})^{1/3}\sqrt{1+x/\ell_d},&t>T_c.
 \end{cases}
\]
The two expressions coincide at $T_c$ for large $d$.

\begin{headline}[Expected regret on the ball]\label{thm:frontier}
For sufficiently large $d$ and all integer $T\ge1$,
\[
\begin{split}
 \mathcal R_d(T)&\lesssim A_d^{\rm c}(T)\le A_d(T),\\
 A_d(T)&\lesssim\min\{T,\sqrt d\,T^{3/4},
           d^{3/2}\sqrt T\,(1+\log_+(T/d^4))\},\\
 \min\{T,\sqrt d\,T^{3/4},d^{4/3}\sqrt T\}
 &\lesssim S_d^{\rm c}(T)\le S_d(T)
 \lesssim\min\{T,\sqrt d\,T^{3/4},d^{17/12}\sqrt T\,\log^s(2dT)\}
\end{split}
\]
for an absolute $s>0$. Thus both games have order
$\min\{T,\sqrt d\,T^{3/4}\}$ through $d^{10/3}$, and the oblivious
game retains that order through $T_c$.
\end{headline}

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Horizon & Lower bound for $A_d^{\rm c}/(d^{3/2}\sqrt T)$
        & Upper bound for $A_d/(d^{3/2}\sqrt T)$\\
\midrule
$d^2\le T\le T_c$ & $(T/d^4)^{1/4}$ & $(T/d^4)^{1/4}$\\[2pt]
$T=d^4$ & $\ell_d^{1/3}/L_d^{1/6}$ & $1$\\[2pt]
$T=\lceil d^{4+\eta}\rceil$
 & $\sqrt\eta\, L_d^{1/3}/\ell_d^{1/6}$ & $1+\eta\log d$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Entries omit absolute factors, with fixed $\eta>0$ in the last row.
In particular, a constant times $d^{3/2}\sqrt T$ cannot be an upper
bound on the entire polynomial range. The ratio of our bounds at
$d^4$ is of order $L_d^{1/6}/\ell_d^{1/3}$. We do not know whether
the ratio $A_d(d^4)/d^{7/2}$ tends to zero.

\begin{headline}[One distribution for all learners]\label{thm:prob}
Let $\mathcal K$ be a convex body with $B\subseteq\mathcal K\subseteq H B$,
$H\ge1$, and $t=T/H^2\ge d^3$. For sufficiently large $d$ there is
one law on oblivious sequences of convex $[0,1]$-valued losses on
$\mathcal K$, each $1/(8H)$-Lipschitz and all with the same unique
minimizer on each sequence, such that every policy and every $1/d\le\lambda\le1$ satisfy
\[
 \PP\{R_T<c\lambda H\mathcal R_d(t)\}\le C\lambda .
\]
For a fixed $\lambda=\lambda_0>0$ this probability is also at most
$C\exp(-c'(1+\log_+(t/T_c)/\ell_d))$. All constants are absolute.
\end{headline}

Here~\eqref{eq:model} uses $\mathcal K$ in place of $B$.
The probability includes the sequence and the learner's seed.
For each policy a deterministic sequence attains at least the resulting
success probability at a specified threshold, by averaging. No single
deterministic sequence can defeat every policy, since a constant policy
could play its minimizer. At long horizons $H\sqrt{T/H^2}=\sqrt T$.
The radius still enters the logarithms and determines when the bound
starts to apply. The Lipschitz
constant is in the displayed coordinates.

\subsection{Why the fourth power arises}

The intersection of $\sqrt d\,T^{3/4}$ with $d^{3/2}\sqrt T$ is $d^4$.
To see why the first scale is attainable as a lower bound for so long,
consider blocks with orthogonal directions $h_i$. A single point
$x=\sum_i a h_i$ must contain every desired coordinate. Putting a wall
at radius comparable to $a$ stops the learner from amplifying a weak
directional signal. It also excludes $x$. Cutting the dual ball defining
the wall restores feasibility, at the cost of possible information about
later directions. With equal coordinates the cuts can be made rare
when $a$ is of order $\sqrt{\log d/d}$. This elementary construction
already gives the short rate through order $d^4/\log^2 d$.

The next step is to separate the displacement $a$ from the precision
$\tau$ at which the learner can use it. Lift $x$ to $(x,Ax)$ for an
unknown matrix $A$. A new direction is observable only near the graph
of $A$. Estimating $A$ pays off across many blocks, so an argument that
charges for learning it afresh in each block would give a spurious lower
bound. We keep a posterior matrix for the remaining columns, and charge
a separate score for each new direction. With height $b$ over $T$ plays,
the two sufficient conditions at one precision are, up to constants,
\[
 T b^2 a/\tau\lesssim d^3,\qquad T b^2\tau^2\lesssim d^2 .
\]
Their balance gives $\tau^3\asymp a/d$. Setting $b$ proportional to
$\tau$ gives $T_c$. For larger $T$ we successively halve the precision
width and then place fresh graphs at smaller radii. A stopping rule
using only the observed excess converts the two charges into a probability
bound. All the stages still have one final comparison point.

For the long-horizon upper bound a different difficulty appears.
Paying entropy for a fine net introduces a $\log T$ even near $d^4$.
We use a coarser cell containing the optimal point. Inside it, the
conditional mean moves as a martingale and its squared movements cost
at most the squared cell diameter. A Gaussian integration formula for
a finite cloud lets us use both kinds of information in the same round.
The resulting policy is an existence result.

\paragraph{Organization.}
Section~\ref{sec:explicit} gives explicit bounds and the separation.
Section~\ref{sec:context} compares the assumptions with previous work.
Section~\ref{sec:tools} gives the short policy and scalar channel.
Sections~\ref{sec:graph} and~\ref{sec:long} prove the graph lower bounds
and the long upper bound. Appendix~\ref{sec:lower} gives the elementary
construction with explicit constants. Appendices~\ref{sec:stages}--\ref{sec:realized}
prove the stochastic upper bound without an external bandit theorem.

\section{Explicit bounds and the dimension gap}\label{sec:explicit}

For reference we give a second, elementary lower construction, with
numerical constants and a dimension cutoff. It needs only a sequence
of sign tests. Together with the two upper bounds below, it proves a polynomial
separation independently of the graph argument.

\subsection{Oblivious losses}

\begin{theorem}[Large horizons]\label{thm:main}
For every fixed $0<\eta\le 1$, every integer $d\ge\max\{4096,256/\eta\}$ and
every integer $T\ge\lceil d^{4+\eta}\rceil$,
\begin{equation}\label{eq:main}
 \boxed{\displaystyle \Reg\ \ge\ \frac{10^{-4}}{192}\sqrt{\eta}\,d^{3/2}\sqrt T .}
\end{equation}
The bound holds even if the losses are $1/8$-Lipschitz and have a common
minimizer. One law on complete sequences works against every policy for
each choice of parameters. There is no upper restriction on $T$.
\end{theorem}

In particular, $\eta=1/2$ gives a universal coefficient for $T\ge\lceil
d^{9/2}\rceil$. A second choice of parameters gives a bound for shorter
horizons as well.

\begin{theorem}[All horizons and the fourth power]\label{thm:all}
For integers $d\ge4096$ and $T\ge1$, even with $1/8$-Lipschitz losses
sharing a minimizer,
\begin{equation}\label{eq:all}
 \Reg\ \ge\ \frac{10^{-4}}{12\sqrt{128}}
 \min\left\{T,\ \sqrt d\,T^{3/4},\quad
                \frac{d^{3/2}\sqrt T}{\sqrt{\log(2d)}}\right\}.
\end{equation}
In addition, put $M=d/(64\log(2d))$, $z=\sqrt T/(dM)$. If $z\ge1$, then
\begin{equation}\label{eq:transition}
 \Reg\ge\frac{10^{-4}}{12}\,d\sqrt{T\min\{d/256,\ M(1+\log z)/8\}}.
\end{equation}
In particular for an absolute $c>0$,
\begin{equation}\label{eq:fourth}
 A_d(d^4)\ge c\,d^{7/2}\sqrt{\frac{\log\log d}{\log d}} .
\end{equation}
\end{theorem}

\begin{theorem}[Short horizons]\label{thm:short}
For every $d,T\ge1$,
\begin{equation}\label{eq:short}
 \Reg\le\min\{T,\ 4\sqrt d\,T^{3/4}\}.
\end{equation}
Consequently $A_d(d^3)=\Theta(d^{11/4})=o(d^{3/2}\sqrt{d^3})$ as
$d\to\infty$. The same order holds at $d^3$ under the loss restrictions
of Theorem~\ref{thm:all}.
\end{theorem}

For $T=\lceil d^p\rceil$ and fixed $p<4$, the bound in~\eqref{eq:short} divided by
$d^{3/2}\sqrt T$ tends to zero. For fixed $p>4$, Theorem~\ref{thm:main}
with $\eta=\min(1,p-4)$ gives a positive lower bound on the
normalized minimax value. Theorem~\ref{thm:frontier} strengthens
the latter conclusion to divergence.
\subsection{Independent losses}

\begin{theorem}[Bounded stochastic losses]\label{thm:stoch}
There are absolute $C,s>0$ such that for all $d,T\ge1$,
\begin{equation}\label{eq:stoch}
 S_d(T)\le\min\{T,\ C d^{17/12}\sqrt T\,\log^s(2dT)\}.
\end{equation}
For each $d,T$ a single policy achieves the same bound on expected
pseudo-regret
$\EE\sum_{t=1}^T(f(Y_t)-\inf_B f)$ for every admissible scalar oracle below.
For a fixed measurable convex $f:B\to[0,1]$ the responses satisfy
\[
 Z_t\in[0,1],\qquad \mathbb E[Z_t\mid\mathcal G_t]=f(Y_t)\quad\text{a.s.}
\]
The pre-observation $\sigma$-fields $\mathcal G_t$ increase with $t$.
Each contains the public history, private state and all coins
drawn through the choice of $Y_t$, including the current query-generation
coins. After observing $Z_t$, the learner draws each new coin independently
of the entire preceding history, including $Z_t$. Only the i.i.d. field
model in~\eqref{eq:model} is used for the realized comparator.
\end{theorem}

\begin{corollary}[Separation in dimension]\label{cor:gap}
At $T=d^5$ we have
\begin{equation}\label{eq:gap}
 \frac{S_d(d^5)}{A_d(d^5)}=O\!\left(d^{-1/12}\log^s(2d)\right)=o(1).
\end{equation}
More generally, fix $\epsilon>0$ and a finite $p\ge11/3+\epsilon$.
For $d^{11/3+\epsilon}\le T\le d^p$,
\begin{equation}\label{eq:poly}
 \frac{S_d(T)}{A_d(T)}
 =O_p\!\left(d^{-\min\{\epsilon/4,1/12\}}\log^{s+1/2}(2d)\right)=o(1).
\end{equation}
Both conclusions remain true when both minimax problems are restricted to
$1/8$-Lipschitz losses with a common minimizer. In the stochastic restriction
one fixed point minimizes a draw almost surely.
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:main} with $\eta=1$ in~\eqref{eq:gap}. For the
general claim divide~\eqref{eq:stoch} by~\eqref{eq:all}. The result is
at most an absolute constant times
\[
 \log^s(2dT)\max\left\{\frac{d^{17/12}}{\sqrt T},\,
 \frac{d^{11/12}}{T^{1/4}},\ d^{-1/12}\sqrt{\log(2d)}\right\}.
\]
The first two entries are at most $d^{-5/12-\epsilon/2}$ and
$d^{-\epsilon/4}$, respectively. The logarithm is $O_p(\log(2d))$.
Restricting the stochastic class cannot raise its minimax regret, and the
oblivious lower bounds already hold in the smaller class.
\end{proof}

Here the constant in~\eqref{eq:poly} may be chosen for each $p$
uniformly in all $0<\epsilon\le p-11/3$. This comparison alone gives
no uniform little-oh over superpolynomial horizons.

\paragraph{Formal scope.}
Lean 4 verifies the bounds in
Theorems~\ref{thm:main}--\ref{thm:stoch} and Corollary~\ref{cor:gap}
using a Gaussian large-gap policy for Theorem~\ref{thm:stoch}, while
Theorems~\ref{thm:frontier} and~\ref{thm:prob} have analytic proofs only.

\section{Relation to earlier bounds}\label{sec:context}

\paragraph{Adversary and comparator.}
Bubeck, Eldan and Lee~\cite[Section~1.1, Conjecture~1]{BEL}
proposed the $d^{3/2}\sqrt T$ scale up to logarithms for large dimension
and horizon, with a computational requirement on their polytopes.
In the adaptive game the loss can depend measurably on the past before
the learner's fresh draw. On general bodies mt0-svg~\cite[Theorem~1.4]{MT}
gives an adaptive mean lower bound of order $d^{3/2}\sqrt T/\log d$
for $d\ge4\cdot10^6$, $T\ge d^{10}$. The construction has nonnegative
regret and a common minimizing tip. Its next loss depends on the posterior,
so fixing the tip and adversary randomness need not fix the losses across
learner seeds. The fixed-loss clause (ii) of the same theorem gives,
for $\ell=\log(1/\delta)\ge60$ and $T\ge d^6\ell$ in that dimension range,
a threshold $8\cdot10^{-6}d\sqrt{T\ell}/(\log d\sqrt{\log T})$
with probability greater than $\delta$. Increasing $\ell$ to gain a
power of $d$ reduces this probability exponentially. In
Theorem~\ref{thm:prob} the losses are fixed before any play and a
fixed positive probability suffices for the expectation lower bound.

Gao and Gao~\cite[Theorem~1.1(2) and Sections~2--3]{GG} give order
$\sqrt{T\log(2T)}$ on an interval, with a lower bound using exact
observations of successive quadratics. Their comparator is close to
the successive centers and need not minimize each loss. Composing
with $y\mapsto(1+y_1)/2$ already rules out a uniform log-free
$O(d^{3/2}\sqrt T)$ upper bound at fixed $d$ in the full class.
Our growing-dimensional example gives a diverging factor at polynomial
horizons with a common minimizer. The use of progressively finer
locations in their upper bound is also relevant to Section~\ref{sec:cells}.

\paragraph{Related constructions.}
Bakhtiari, Lattimore and Szepesv\'ari~\cite[Lemma~10 and Theorems~11--12]{BLS}
use a dent near a minimizing point for Thompson sampling and a one-round
information-ratio obstruction. The lower bound here must survive
adaptively chosen queries over many rounds. The coordinate tests in
Appendix~\ref{sec:lower} are related to Shamir's adaptive sign tests
\cite[Lemma~4]{Shamir}. Rajaraman and Han~\cite[Theorem~1.2 and
Sections~2--3]{RH} use a hidden linear graph for stochastic optimization
with a fixed Lipschitz objective and Gaussian observations. They obtain
the lower scales $\sqrt d\,T^{3/4}$ from order $d^2$ to $d^{10/3}$ and
$d^{4/3}\sqrt T$ thereafter. For bounded feedback see also Wu and
Peng~\cite[Corollary~2]{Smooth} and Peng and Wu~\cite[Section~8]{Contracted}.
Section~\ref{sec:onegraph} recovers the bounded comparison in our notation.
The additional issue for the oblivious construction is to retain all
information about a common map as the tested direction and precision
change. The deterministic zero-path-budget case of~\cite[Theorem~1]{Dynamic}
concerns the static benchmark with logarithmic losses in the rates.

\paragraph{Adversarial upper comparisons.}
Lattimore~\cite[Theorem~1]{Lat} gives $O(d^{5/2}\sqrt T\log(2T))$ on
the ball. Fokkema, van der Hoeven, Lattimore and Mayo~\cite[Theorems~1--2]{FHM}
give $\widetilde O(d^{7/2}\sqrt T)$ for adversarial losses and
$\widetilde O(Md^2\sqrt T)$ for a fixed loss with stochastic noise,
with $M=d^{-1/2}$ available in the latter on a symmetric ball.
These bounds allow bounded losses without global Lipschitz continuity.

For the comparison with Bakhtiari, Jamieson, Lattimore and Ratliff
\cite[Theorem~2]{BJLR}, use zero observation noise on
$K=\sqrt d\, B$ and losses $f_t(y/\sqrt d)$. Regret is unchanged,
$B\subseteq K\subseteq 2dB$ and their parameter
$M=\max\{d^{-1/2},\EE\pi_K(U)\}$ equals $d^{-1/2}$ because the gauge
$\pi_K$ is constant on the unit sphere, where $U$ is uniform.
Their high-probability bound then gives
$O(d^{3/2}\sqrt T\log^5(2dT))$ in expectation, using failure probability
$1/(2T)$ for $T\ge2$ and $R_T\le T$. He and Zhang~\cite[Theorem~1]{HZ}
on the ball obtain $O(d L^{3/2}\sqrt{(d+L)T})$ in expectation for
$L=\log(e dT)$, by taking failure probability $(T+1)^{-2}$. Both results
allow adaptive losses. See also the oracle model of~\cite[Theorem~1.2]{MT}.
Our upper bound uses obliviousness and gives no running-time guarantee.
For the short policy, Flaxman, Kalai and McMahan~\cite[Theorems~1--2]{FKM}
distinguish bounded from Lipschitz losses.
Lattimore~\cite[Assumption~6.1 and Theorem~6.13]{LatBook} gives
$1+4(\vartheta\log T)^{1/4}\sqrt d\,T^{3/4}$ with constant barrier
parameter $\vartheta$ available on the ball. We avoid the logarithm
by matching the sampling and smoothing densities.

\paragraph{Stochastic upper comparisons.}
Lattimore and Gy\"orgy~\cite[Theorem~1]{LG} develop second-order
Gaussian updates for unconstrained Lipschitz optimization with
conditionally subgaussian noise. Our stochastic argument builds most
directly on mt0-svg~\cite{MS}. Theorem~1.1 there gives the exponent
$17/12$ for a 1-Lipschitz objective with independent centered
unit-subgaussian noise, possibly with different laws by round.
Theorem~10.1 and Lemma~10.2 treat bounded i.i.d.\ 1-Lipschitz fields
against the realized optimum. That work already discusses the power
$11/3$ and comparison to adaptive adversaries. Its field result would
suffice for the restricted stochastic side of Corollary~\ref{cor:gap}.

We adapt the stage reduction, Gaussian frame and width proof,
free energy, perspective filter, randomized levels and acceleration
of~\cite[Sections~2--8 and Appendices~C, D, F]{MS}. Rescaling by a
Lipschitz constant on a shrunken ball could lose a power of the target
precision. Instead we use the radial extension of~\cite[Section~3]{FHM},
differentiate its known penalty exactly, and normalize updates on which
that penalty is large. A convex cutoff and a signed Gaussian read replace
the paired probes and variance calibration in~\cite{MS}. This argument
needs bounded observations. It does not cover arbitrary subgaussian noise.

The exponent in Theorem~\ref{thm:stoch} has since been improved for both
bounded models, first to $17/12-1/(6\cdot10^{10})$ by Wu and
Peng~\cite[Theorem~1.1]{Below}, then to
$\alpha=(345+\sqrt2)/246$ by Peng and Wu~\cite[Theorem~1.1]{Contracted}.
Using the latter result in the division in Corollary~\ref{cor:gap}
gives a separation for every fixed horizon power $p>4\alpha-2$
(about $3.633$), with saving
$\min\{(p-4\alpha+2)/4,3/2-\alpha\}$ up to logarithms.
Only this sharper comparison invokes that theorem.

\section{One-point estimates and bounded observations}\label{sec:tools}
\subsection{Smoothing with the law of the play}\label{sec:short}

We use one-point descent in the spirit of Flaxman, Kalai and
McMahan~\cite{FKM}. A density that vanishes quadratically at the boundary
lets us differentiate the very average whose cost the learner pays.

\begin{proof}[Proof of Theorem~\ref{thm:short}]
Fix $0<\delta<1$. Draw $U$ with density
$k(u)=c_d(1-|u|^2)_+^2$ on $\RR^d$, where $c_d$ normalizes the mass and
$s_+=\max\{s,0\}$. At center $x_t\in B$ play
$Y_t=(1-\delta)x_t+\delta U_t$ using a fresh draw. Put
\begin{equation}\label{eq:score}
 g_t=\frac{1-\delta}{\delta}f_t(Y_t)\frac{4U_t}{1-|U_t|^2},\qquad
 F_t(x)=\EE f_t((1-\delta)x+\delta U).
\end{equation}
The draw is interior almost surely. Set the score to zero on the null
sphere. Extend $f_t$ by zero outside $B$ solely to differentiate the
translated density in the integral for $F_t$. Since $k$ is compactly
supported and $C^1$, with gradient $-4c_du(1-|u|^2)_+$, differentiation
under the integral gives $\EE_t g_t=\nabla F_t(x_t)$, where $\EE_t$
conditions on the past. Convexity holds on $B$, so this derivative gives
the supporting inequality along feasible segments even at a boundary
center. No convexity of the extension is needed. Moreover,
\begin{equation}\label{eq:moment}
 \EE_t|g_t|^2\le V/\delta^2,\qquad
 V=16\frac{\int_0^1 r^{d+1}\,dr}{\int_0^1 r^{d-1}(1-r^2)^2\,dr}
   =2d(d+4)\le10d^2 .
\end{equation}
Start at $x_1=0$ and set $x_{t+1}=\operatorname{proj}_B(x_t-\alpha g_t)$.
For fixed $x\in B$, expand the squared distance to $x$ before projection to obtain
\[
 2\alpha g_t\cdot(x_t-x)\le |x_t-x|^2-|x_{t+1}-x|^2+\alpha^2|g_t|^2.
\]
Taking expectations and summing yields
$\sum_t\EE(F_t(x_t)-F_t(x))\le 1/(2\alpha)+\alpha TV/(2\delta^2)$.
But $\EE_t f_t(Y_t)=F_t(x_t)$ exactly, and $F_t(x)\le f_t(x)+\delta$
by convexity and the loss range. With $\alpha=\delta/\sqrt{TV}$ we get
$\sqrt{TV}/\delta+T\delta$ against every fixed comparator. The sequence
is deterministic, so taking the infimum after expectation gives the
required comparison. Use $\delta=(V/T)^{1/4}$ when
this is less than one, giving $2V^{1/4}T^{3/4}\le4\sqrt d\,T^{3/4}$.
Otherwise $T\le V^{1/4}T^{3/4}$ and the trivial bound suffices.
At $T=d^3$ the middle entry of~\eqref{eq:all} is the smallest for all
sufficiently large $d$, proving the asserted order.
\end{proof}

\paragraph{A smaller constant.}
One may subtract $1/2$ from the observation and use the density
proportional to $(1-|u|^2)_+^a$ for $a>1$. The score becomes
$2aU/(1-|U|^2)$, with mean zero. The beta integral for
$|U|^2\sim\operatorname{Beta}(d/2,a+1)$ gives the square root of the
second-moment bound, before scaling by $(1-\delta)/\delta$, as
\[
 D_a=\tfrac12\sqrt{d(d+2a)a/(a-1)}.
\]
For $\delta<1$ take $\alpha=\delta/((1-\delta)D_a\sqrt T)$.
Optimizing $T\delta+D_a\sqrt T(1-\delta)/\delta$ over
$0<\delta\le1$ (play a fixed random point at $\delta=1$) gives
$2\sqrt{D_a}T^{3/4}-D_a\sqrt T$ for $T>D_a^2$ and $T$ otherwise.
Differentiation gives $a=1+\sqrt{1+d/2}$, hence leading coefficient
$\sqrt2+o(1)$ on $\sqrt d\,T^{3/4}$. This coefficient concerns the
bound for this policy, without a matching lower constant.

\subsection{A channel implemented by the loss}\label{sec:channel}

For $s\in[0,1/2]$ put $g_s(u)=u+su(1-u)$ and let $\nu_s$ be the
law of $g_s(U)$ for a uniform $U$ on $[0,1]$. If $s$ is a convex
function of the action with values in this interval, a single draw
$U$ gives a convex loss on the entire domain. The only randomness the
learner observes is its exact evaluation at the chosen action.

For distributions with densities $p,q$ relative to a common measure write
$\KL{P}{Q}=\int p\log(p/q)$ and $\TV(P,Q)=\frac12\int|p-q|$. For later use,
if $0\le V\le b$ then
\begin{equation}\label{eq:pinsker}
 |\EE_P V-\EE_Q V|\le b\,\TV(P,Q)\le b\sqrt{\KL{P}{Q}/2}.
\end{equation}
Indeed the positive and negative parts of $p-q$ each have mass $\TV(P,Q)$.
For the second inequality let $A=\{p\ge q\}$. Jensen's inequality for
$z\log z$ on $A$ and its complement bounds the divergence below by the
binary divergence between $P(A)$ and $Q(A)$. As a function of its first
argument $r$, the latter has second derivative $1/[r(1-r)]\ge4$ and vanishes
with zero derivative at equality. Thus it is at least
$2(P(A)-Q(A))^2$, with boundary cases obtained by limits.

\begin{lemma}[Scalar feedback]\label{lem:channel}
For $s,t\in[0,1/2]$, the law $\nu_s$ has mean $1/2+s/6$ and density
$p_s(z)=((1+s)^2-4sz)^{-1/2}$ on $[0,1]$. It satisfies
\begin{equation}\label{eq:channel}
 \frac{(s-t)^2}{18}\le\KL{\nu_s}{\nu_t}\le54(s-t)^2 .
\end{equation}
\end{lemma}

\begin{proof}
The mean follows by integration. With $u_s=g_s^{-1}(z)$, change of variables
gives $p_s(z)=1/[1+s(1-2u_s)]\in[2/3,2]$. Squaring the denominator gives
the stated formula. Differentiating $g_s(u_s)=z$ yields
\[
 |\partial_s u_s|=\frac{u_s(1-u_s)}{1+s(1-2u_s)}\le\tfrac12,\qquad
 |\partial_s\log p_s(z)|
 =\frac{|1-2u_s-2s\partial_s u_s|}{1+s(1-2u_s)}\le3 .
\]
Hence $|\partial_s p_s|\le6$. Using $\log z\le z-1$ and the density bounds,
\[
 \KL{\nu_s}{\nu_t}\le\int_0^1\frac{(p_s-p_t)^2}{p_t}\,dz
 \le\tfrac32\,6^2(s-t)^2 .
\]
The lower bound follows from~\eqref{eq:pinsker} applied to the identity
function and the difference in means.
\end{proof}

\paragraph{Likelihoods at a fixed history.}
We will repeatedly use the chain rule. Given initial variables of common law
(including the seed), the policy at a specified history chooses the same action
in both experiments. If the feedback parameters at that history are $s_t$
and $s_t'$, then the likelihood ratio for the observations is the product of
$p_{s_t}(Z_t)/p_{s_t'}(Z_t)$. The action coordinates are common measurable
functions of the seed and history. Taking logarithms and conditioning one step
at a time gives the divergence as
\begin{equation}\label{eq:chain}
 \sum_t \EE_{\mathrm{first}}\KL{\nu_{s_t}}{\nu_{s_t'}} .
\end{equation}
No continuity of the policy or coupling of realized histories is needed.

\section{Sequential tests on a hidden graph}\label{sec:graph}

We prove the lower bounds of Theorems~\ref{thm:frontier} and~\ref{thm:prob}.
Each scalar observation can carry two kinds of information. A matrix
can be learned once and used in many blocks. A direction learned in one
block will be of no use in estimating the next direction. We first give
the experiment in which this distinction is exact. We then change the
losses to give them a common minimum.

\subsection{One stage and its auxiliary experiment}\label{sec:aux}
Write $k=\lfloor d/2\rfloor$. Use the first $2k$ coordinates, in two
copies of $\mathbb R^k$, and ignore any last coordinate for now. We work
on a body $B\subseteq\mathcal K\subseteq H B$, $H\ge1$. In a stage of
radius $0<R\le1$ and center $c$ with $|c|\le1/2$, the active coordinates
of a play $Y$ become $y=(z,w)=(Y-c)/R$ after projection.
Thus $|y|\le2H/R$. We use $m\le k/4$ consecutive blocks of $n$ plays,
$M=mn$, divided as evenly as possible into $P\le m$ consecutive phases
of whole blocks. Put
\begin{equation}\label{eq:widths}
 a=\frac1{8\sqrt m},\quad Q=128a,\quad
 \delta_j=2^{1-j}\tau,\quad 0<\tau\le a/16,\quad
 s_j=b/\delta_j,\quad 0<s_P\le R/(128H).
\end{equation}
The parameter $a$ is the coordinate of the comparison point in each new
direction. A much smaller $\delta_j$ can be the distance to the graph
at which that direction stops affecting the reading. The height $b$ is
constant across phases.

Take a $k$-by-$k$ matrix $A$ of density proportional to
$\chi(A)^2\exp(-10^4 k\|A\|_{\rm F}^2/2)$, where $\chi$ is one up to
operator norm $1/2$, decreases linearly to zero at norm one and vanishes
thereafter. Then $\|A\|\le1$ and
\begin{equation}\label{eq:cutscore}
 \EE\|2\nabla\chi/\chi\|_{\rm F}^2\le C e^{-c_1 k}.
\end{equation}
Indeed the uncut matrix has independent $N(0,1/(10^4 k))$ entries.
Two $1/4$-nets of size at most $9^k$ detect norm above $1/2$ by a
bilinear form above $1/4$ in absolute value. Apply the scalar Gaussian
tail and use $\|\nabla\chi\|_{\rm F}\le2$ almost everywhere and cancellation
of $\chi^2$ in the integral. Constants $C,c_i>0$ in this proof are absolute.

Independently of $A$, draw an ordered orthonormal frame as follows.
Let $D_i$ be the orthogonal complement of $h_1,\ldots,h_{i-1}$,
$p=k-i+1$ its dimension and $P_i$ its orthogonal projector. Draw
$g_i$ conditionally Gaussian in $D_i$ with covariance $I_{D_i}/p$,
and set $h_i=g_i/|g_i|$. Use a fixed measurable unit vector in $D_i$
at zero. Coordinates in successive complements can be chosen by
Gram--Schmidt on the projected standard basis, skipping zero residuals.
Define
\[
 x=a\sum_{i=1}^m h_i,\qquad v=(x,Ax),\qquad
 e=w-Az,\quad u=P_i z,\quad J_i y=(u,w-A(I-P_i)z).
\]
We have $|v|\le\sqrt2/8$, $\|J_i\|\le\sqrt2$ and
$|e|\le\sqrt2|J_i y|$. The second component of $J_i y$ subtracts the
contribution of the old columns. This makes the outer constraint
independent of the columns still to be learned.

In block $i$ of phase $j$ write $g=g_i$, $\delta=\delta_j$ and $s=s_j$.
For the auxiliary experiment use
\begin{equation}\label{eq:nullgraph}
\begin{split}
 L_i(y)&=\delta(1/4-g^\top u/a),\\
 F_i^0(y)&=\max\big\{0,\ \min(1024\delta,L_i(y)),\
 |e|-\delta,\ 4(|J_i y|-Q),\ 16(|y|-2)\big\}.
\end{split}
\end{equation}
Observe $Z=g_{sF_i^0(y)}(U)$, where $g_\theta$ is the scalar channel
of Lemma~\ref{lem:channel} and $U$ is a fresh uniform. Here the subscript
$\theta$ denotes a scalar, distinct from a direction $g_i$.
The field $F_i^0$ is only used for the analysis. Its upper bound is
$32H/R$, so the channel is legal. Set $I=\mathbf1_{\{|J_i y|\le2Q\}}$.
When $I=0$ the fourth branch dominates the residual and the clipped
test. When $I=1$ we have $|u|\le2Q$ and $|e|\le\delta+F_i^0(y)$.
In particular a nonzero derivative with respect to $g$ requires
$I=1$ and $|e|\le1025\delta$. In these statements the action is held
fixed.

\subsection{Information that persists across blocks}\label{sec:matrixprice}
For analysis disclose $g_i$ and then $Ah_i$ at the end of block $i$.
The policy need not use these disclosures. Write $\mathcal F$ for the
history before a read including previous disclosures, the private seed
and any independent initial state. Fix the center and radius of the
stage. In the auxiliary experiment $I$ is known given $\mathcal F$,
and the current $g$ is fresh on entry to the block.

We allow a predictable indicator $\iota_t$ of taking a reading, initially
one and zero after stopping. On skipped rounds use a dummy symbol carrying
no information and continue the scheduled disclosures. This convention
will let us bound a lower tail without revealing the latent loss.
All posterior expectations below refer to this experiment.

On $D_i$ let $S$ be the sum of $2\nabla\chi/\chi$ and the gradients in
$A$ of the past log likelihoods of the stage, restricted to the remaining
columns. In the joint posterior of the remaining matrix and the current
direction, the matrix score (gradient of the log density) is
\[
 C_A=S-10^4 k A|_{D_i}.
\]
Indeed, for a specified transcript every chosen action, including a
stopping decision, is fixed in the likelihood. In orthogonal column
coordinates the Gaussian factor splits. Disclosed columns restrict the
other density factors to an affine slice. The conditional normalizer is
constant in the variables being differentiated. Future directions
integrate out. These density formulas can be applied for each fixed
private seed and then averaged, without a regularity assumption on its
space.

Set $B_A=I_{D_i}+k^{-2}\EE[S^\top S\mid\mathcal F]$ and
$\xi=u^\top B_A^{-1}u$. Two consequences of the score bound are
\begin{equation}\label{eq:twocharges}
 \sqrt{\xi}\le C\EE[|e|\mid\mathcal F],\qquad
 \xi\,\PP(|e|\le t\mid\mathcal F)\le C t^2 \quad(t>0).
\end{equation}
For $u\ne0$ let $h=B_A^{-1}u/\xi$. Then $h^\top u=1$ and
$\EE[|C_A h|^2\mid\mathcal F]\le C k^2/\xi$, by $\|A\|\le1$.
Perturb row $j$ of the remaining matrix in direction $h^\top$ and
differentiate the $j$th coordinate of $e/(|e|^2+\omega)$, $\omega>0$.
The negative sum of the derivatives is
\[
 \frac{k}{|e|^2+\omega}-\frac{2|e|^2}{(|e|^2+\omega)^2}
 \ \ge\ \frac{k-2}{|e|^2+\omega}.
\]
Integration by parts and Cauchy--Schwarz give
$(k-2)D_\omega\le C k\sqrt{D_\omega/\xi}$ for
$D_\omega=\EE[(|e|^2+\omega)^{-1}\mid\mathcal F]$.
Let $\omega\downarrow0$ and use Jensen's inequality and Markov's
inequality, respectively. At $u=0$ both claims are immediate.
The integrations by parts here and below hold along lines. The matrix
cutoff vanishes on the boundary, the likelihoods are positive and locally
Lipschitz, and Gaussian decay controls the direction variable. On ties,
weak derivatives of equal Lipschitz branches agree almost everywhere
on the equality set.

The score of one channel reading in its parameter is centered with
absolute value at most six by Lemma~\ref{lem:channel}. The new matrix
score has right factor $u$ and left norm at most $6sI \iota_t$.
Its conditional mean given the latent variables and the past is zero.
Consequently, before any new disclosure, the next posterior matrix obeys
\[
 \EE[B_A^+\mid\mathcal F]\preceq B_A+36s^2 I \iota_t uu^\top/k^2 .
\]
To measure information at a specified precision take $0<\rho\le1$ and
write $B_\rho=(1-\rho)I_{D_i}+\rho B_A$,
$\xi_\rho=u^\top B_\rho^{-1}u\le\min(|u|^2,\xi/\rho)$.
The tangent inequality for log determinant bounds the expected increase
of $\log\det B_\rho$, conditionally on $\mathcal F$, by
\begin{equation}\label{eq:mapdrift}
 \frac{36s^2 I \iota_t\rho\xi_\rho}{k^2}
 \le \frac{C s^2\sqrt\rho\,Q}{k^2}
 \iota_t\big(\delta+\EE[F_i^0(y_t)\mid\mathcal F]\big).
\end{equation}
We took the geometric mean of the two bounds on $\xi_\rho$ and applied
\eqref{eq:twocharges}. The tangent inequality follows from
$\log r\le r-1$ on eigenvalues after congruence by the inverse square root.

At disclosure of $g_i$ the conditional expectation of the old matrix
does not change, by the tower property. Compress only now to $h_i^\perp$
inside $D_i$. For a matrix above identity the deleted Schur complement
is at least one, so the log determinant cannot increase. Disclosure of
$Ah_i$ has conditional expectation equal to this compression for the new
matrix, since the score on that slice is the old score restricted to the
remaining columns. Concavity at each disclosure gives no positive
expected charge. The initial log determinant has expectation at most
$C e^{-c_1 k}$ by~\eqref{eq:cutscore}.

For phase $l$ put
\[
 C_l=\sum_{t\ \mathrm{in}\ l}\EE\big[\iota_t(1+F_{i(t)}^0(y_t)/\delta_l)\big],
 \qquad n_i'=\sum_{t\ \mathrm{in\ block}\ i}\EE \iota_t .
\]
When studying a block in phase $j$, use $\rho=(\delta_j/\tau)^2$
from the start of the stage. Up to any time in this block the total
expected map charge, including initialization, is at most
\begin{equation}\label{eq:discount}
 C e^{-c_1 k}+\frac{C b^2Q}{k^2\tau}
                  \sum_{l\le j}2^{l-j} C_l .
\end{equation}
Indeed $s_l^2\delta_l\sqrt\rho=b^2 2^{l-j}/\tau$.
The matrix itself persists. Only the value of old information for
a finer test has decreased.

\subsection{A direction and an observable stopping rule}\label{sec:direction}
Let $C_g$ be the score in $g$ of the same joint posterior. Write
\[
 H_g=p^{-1}\EE[C_g C_g^\top\mid\mathcal F],\qquad
 W=B_\rho+H_g,\qquad \Phi=\log\det(W/2).
\]
At block entry $H_g=I_{D_i}$, so $\Phi\le\log\det B_\rho$ there.
One observation increases $H_g$ in conditional expectation by at most
\[
 \frac{36b^2 I \iota_t}{p a^2}\,
 \PP(|e|\le1025\delta\mid\mathcal F)\,uu^\top .
\]
The contribution to the expected increment of $\Phi$ is at most
$C \iota_t b^2\tau^2/(p a^2)$, since $W^{-1}\preceq B_\rho^{-1}$ and
$\xi_\rho\PP(|e|\le1025\delta\mid\mathcal F)\le C\delta^2/\rho$
by~\eqref{eq:twocharges}. The other contribution is bounded by
\eqref{eq:mapdrift}.

We use a posterior form of the Bayesian Cram\'er--Rao argument
\cite{GL}. Put $\mu_t=\EE[g\mid\mathcal F]$. Integration by parts gives
$\EE[(g-\mu_t)C_g^\top\mid\mathcal F]=-I_{D_i}$.
The block second-moment matrix is positive semidefinite, so $H_g$ is
invertible and $\operatorname{Cov}(g\mid\mathcal F)\succeq H_g^{-1}/p$.
At each deterministic time, including after stopping, $\EE|g|^2=1$.
Thus
\[
 \EE|\mu_t|^2\le p^{-1}\EE\operatorname{tr}(I_{D_i}-H_g^{-1})
 \le 2\EE\Phi/p ,
\]
by $1-1/x\le2\log((1+x)/2)$ and $B_\rho\succeq I_{D_i}$.
The determinant comparison is used in expectation. It does not require
$\Phi$ to be nonnegative on each history.

\begin{lemma}[Stopping by the observed excess]\label{lem:stopping}
Suppose that for a sufficiently small absolute $\zeta>0$,
\begin{equation}\label{eq:budgets}
 \frac{M b^2 Q}{P\tau}\le\zeta k^3,\qquad M b^2\tau^2\le\zeta k^2.
\end{equation}
In the auxiliary stage, for $0<\lambda\le1$,
\begin{equation}\label{eq:stop}
 \PP\left(\max_{r\le M}\sum_{t=1}^r (Z_t-1/2)<\lambda bM\right)
 \le C\left(\lambda+(bM)^{-1}+e^{-c_2 k}\right).
\end{equation}
The same bound holds conditionally on any independent initial state.
\end{lemma}

\begin{proof}
Stop taking readings just after first reaching $\lambda bM$, or at the
end. Let $q=M^{-1}\sum_t\EE \iota_t$ and
$B_0=M^{-1}\sum_t\EE[\iota_t F_{i(t)}^0(y_t)/\delta(t)]$.
The overshoot is at most $1/2$. Predictability and the conditional channel
mean give $B_0\le6\lambda+3/(bM)$.

For a time in block $i$ of phase $j$, the preceding score estimates give
\[
 \EE|\mu_t|^2\le C\left(e^{-c_2k}
 +\frac{b^2 Q}{k^3\tau}\sum_{l\le j}2^{l-j}C_l
 +\frac{b^2\tau^2}{k^2 a^2} n_i'\right).
\]
Average over all $M$ times. Each phase has at most $2M/P$ times,
$\sum_l C_l=M(q+B_0)$, and $\sum_i n_i'=Mq$. Since $n/a^2=64M$,
\begin{equation}\label{eq:stoppedmean}
 \frac1M\sum_t\EE|\mu_t|^2
 \le C\{e^{-c_2 k}+\zeta(q+B_0)\}.
\end{equation}
Keeping $n_i'$ in the direction charge is essential here.

On $|g|\le2$ we have $F_i^0/\delta\ge1/4-g^\top(Iu)/a$. Indeed,
inside the gate $|u|\le256a$ and the affine clip is inactive, while
outside the gate the wall suffices. The expected error in this inequality
is exponentially small, even on active rounds when multiplied by $\iota_t$,
by Cauchy--Schwarz and the Gaussian norm tail at a deterministic time.
Condition on $\mathcal F$ and use $|Iu|/a\le256$. Then
\[
 q/4\le B_0+256\sqrt{q\,M^{-1}\textstyle\sum_t\EE|\mu_t|^2}
       +C e^{-c_2 k}.
\]
By~\eqref{eq:stoppedmean} and $2xy\le x^2+y^2$, choosing $\zeta$ small
gives $q\le C(B_0+e^{-c_2 k})$. The event in~\eqref{eq:stop} requires all
$M$ reads. Until stopping their law agrees with that of the original
experiment. This proves the claim.
\end{proof}

Stopping on the sum of the latent fields would change the posterior
even on histories where no reading had yet been skipped. The scalar sum
in Lemma~\ref{lem:stopping} avoids this extra observation.

\subsection{Widths, radii and a single final point}\label{sec:radii}
Let $t=T/H^2\ge d^3$ be the effective horizon. With $L_k=\log(2k)$
and $\ell_k=\log(2+L_k)$, set
\[
 m_0=\lfloor k/(64 L_k)\rfloor,\quad a_0=1/(8\sqrt{m_0}),\quad
 r_*=(a_0/k)^{1/3},\quad t_*=k^2/r_*^4 .
\]
Thus $a_0\asymp\sqrt{L_k/k}$, $r_*\asymp L_k^{1/6}/\sqrt k$ and
$t_*\asymp T_c$. The balancing relation $k r_*^3=a_0$ is obtained by
making both inequalities of~\eqref{eq:budgets} tight up to constants at
one width and $Q=128a_0$. Use a sufficiently small absolute $s_0>0$.

\paragraph{Up to $t_*$.}
Use one stage at the origin with $R=1$, $P=1$,
$\tau=\sqrt k\, t^{-1/4}$, $b=s_0\tau/H$,
$m=\min(m_0,\lfloor 2^{-18}/\tau^2\rfloor)$ and $n=\lfloor T/m\rfloor$.
For large $k$ we have $64\tau\le a\lesssim \tau+a_0$. Now
$t\tau^4=k^2$ and $t\tau a/k^3=a/(k\tau^3)=O(1)$, as $\tau\ge r_*$.
This proves~\eqref{eq:budgets}. Write $N=J=1$ in this case.

\paragraph{Above $t_*$.}
For $X=t/t_*\ge1$ use $m=m_0$ and
\[
 P=1+\lfloor\min(\log X,\ell_k)/4\rfloor,\qquad
 \tau=r_*/P^{1/3},\qquad \delta_{\min}=2^{1-P}\tau .
\]
Here $\tau/a=o(1)$ and $P\le m$ for large $k$. Define
\begin{equation}\label{eq:groups}
\begin{gathered}
 D=4096a/\delta_{\min},\qquad D_b=4096/\delta_{\min},\qquad
 J=\lceil L_k/\log D\rceil,\\
 \Lambda=\log D+(\log D_b)/J,\qquad
 N=1+\lfloor\log X/(8\Lambda)\rfloor,\\
 n=\lfloor T/(Nm)\rfloor,\qquad b=s_0 k/(\tau\sqrt{T/N}).
\end{gathered}
\end{equation}
Each of the $N$ stages uses independent matrix and frame variables.
In~\eqref{eq:budgets} the two left sides are at most $128s_0^2 k^3$
and $s_0^2 k^2$, since $\tau^3=a/(kP)$.
Here $\log D\asymp\ell_k$, $\log D_b=O(L_k)$ and
$\Lambda\asymp\ell_k$. Also $N\le X$, hence $NM\ge T/2$ eventually,
including the short schedule. Fill spare rounds with constant losses
until the final perturbation below.

Partition the stages in order into groups of $J$ with a possibly
shorter last group. Set $R_1=1$, divide the radius by $D$ at each
stage change and also by $D_b$ at a group change. The extra contraction
allows us to ignore all later groups in defining actual losses.
Indeed $-\log R_N\le(N-1)\Lambda\le(\log X)/8$. On the other hand
\[
 Hs_P=s_0\sqrt N\,P^{2/3}2^{P-1} X^{-1/2}\le R_N/128
\]
by $2^{P-1}\le X^{(\log 2)/4}$, $N,P\le1+\log X$ and small enough
$s_0$. This verifies~\eqref{eq:widths} even for arbitrarily large $T$.
The two schedules give $b\sqrt M\gtrsim k^{5/4}$ and
$Ms_P^2\lesssim k^4$. In the long schedule the latter follows from
\[
 Ms_P^2\le s_0^2 t_* P^{4/3}4^{P-1}
 \lesssim k^4 L_k^{-2/3+\log(4)/4}\ell_k^{4/3}.
\]

\paragraph{A common minimum.}
Number the stages by $r$ and set $c_1=0$,
$c_{r+1}=c_r+R_r v_r$, padding by zero if necessary. All centers have
norm at most $1/2$ by geometric summation. Use $x_*=c_{N+1}$.
In local coordinates at stage $r$ it equals $v+\rho'+\zeta'$,
where $\rho'$ is the sum of the subsequent displacements in this
group divided by $R_r$, and $\zeta'$ is the corresponding sum from later
groups. In the long schedule $|\rho'|\le2/D$ and
$|\zeta'|\le2/D_b\le\delta_{\min}/100$. Both shifts vanish in the
single-stage schedule.

For any vectors $y,x$ in the same space and $l>0$, put
$S(y;x,l)=\sup\{\langle p,y\rangle: |p|\le1,\ \langle p,x\rangle\le l\}$.
It is convex and 1-Lipschitz in $y$ and equals $|y|$ unless
$\langle y,x\rangle>l|y|$. Rational points satisfying strict inequalities suffice, giving joint
measurability.

Write $e(y)=w-Az$, $v'=v+\rho'$,
$\bar g_i=h_i\max(1/2,\min(2,|g_i|))$ and
$\Delta_i=(-a/8-\bar g_i^\top\rho'_z)_+$, where $\rho'_z$ is the
first component. Replace~\eqref{eq:nullgraph} by
\begin{equation}\label{eq:realgraph}
\begin{split}
 F_i(y)=\max\big\{&0,\ \delta(1/4-(\bar g_i^\top z+\Delta_i)/a),\
 S(e(y);e(v'),\delta/2)-\delta,\\
 &4(S(J_i y;J_i v',Q/2)-Q),\ 16(|y|-2)\big\}.
\end{split}
\end{equation}
At $v'$ the affine branch is at most $-\delta/8$,
as $\bar g_i^\top x\ge a/2$. The residual and joint constraints have
slack at least $\delta/2$ and $2Q$, respectively. Since
$\|e\|,\|J_i\|\le\sqrt2$, $\delta\le a/16$ and $|v'|<1$, the later
shift $\zeta'$ preserves all constraints. Thus $F_i$ vanishes at the
local image of $x_*$ on every block.

Use $f_t(Y)=g_{sF_i(y)}(U_t)$ with independent uniforms, one per entire
field. The maximum is convex, bounded by $32H/R$ for all feasible plays,
and 16-Lipschitz in $y$. The parameter lies in $[0,1/4]$ and the
physical Lipschitz constant of the loss is at most $4s/R\le1/(32H)$.
In particular the realized regret is the nonnegative sum
$\sum_t(Z_t-U_t)$ on active rounds, including when the learner is
randomized. All the latent variables can be sampled before play.

\subsection{From the auxiliary experiment to actual regret}\label{sec:change}
Conditional on previous groups and the seed, compare the joint laws of the
current group's latent matrices, frames (including the Gaussian lengths)
and scalar transcript, without the uniforms. In the auxiliary law,
condition at a query on the preceding stages, the current matrix and
the frame and lengths through the present block, as well as the history.
The remaining sum $a\sum_{l>i}h_l$ is zero or uniform on a sphere of
radius at most $1/8$ in at least $3k/4$ dimensions. Later stages in
the group are fresh. These assertions need only hold in the auxiliary
experiment.

A unit projection of a uniform unit vector in dimension $p$ has
moment generating function at most $\exp(t^2/(2p))$ at $t$. Indeed, by polar
integration of a Gaussian the odd moments vanish and its $2j$th moment
is $(2j-1)!!/[p(p+2)\cdots(p+2j-2)]$. Thus the image of the remaining
sum under $(I,A)$ has variance proxy at most $1/k$ in a unit projection.
Conditional also on the later matrices, a projection of $\rho'$ against
a vector of norm at most two has proxy at most $8/(kD^2)$ by independence
and summing squared radius ratios. Missing shifts require no estimate.

The current summand of $J_i v$ has length at most $\sqrt2a$.
A change in the outer support requires a projection of the remaining
frame above $Q/4$ or a projection of $J_i\rho'$ above $Q/8$.
The first has probability at most $\exp(-kQ^2/32)$. For the residual
support $e(v)=0$, so the threshold for the shift is $\delta/2$.
For $\Delta_i$ it is $a/8$ against a vector of norm at most two.
The shift exponents are at least $kD^2\delta_{\min}^2/64$ for the
residual and $kD^2 a^2/1024$ for the affine and outer constraints.
These exponents and $kQ^2/32$ exceed $40L_k$, since $ka^2\ge L_k$.
At any deterministic time $\PP(|g_i|\notin[1/2,2])\le C e^{-c_3 k}$
unconditionally over this stage. Off these exceptional events,
the affine clip is immaterial inside the gate. Outside, even the actual
affine branch is dominated since $\delta\le a/16$.
The auxiliary probability of any discrepancy at a given play is therefore
at most $6(2k)^{-30}$ for large $k$.

For $|y|\ge4$ the common last branch dominates in both fields, and
otherwise their difference is at most 65. By~\eqref{eq:channel}
and~\eqref{eq:chain}, the relative entropy from auxiliary to actual in
this group is at most
\[
 C J M s_P^2(2k)^{-30}\le C J k^{-26}.
\]
Thus probabilities of transcript events, or expectations of $[0,1]$-valued
transcript statistics, change by at most $k^{-11}$ for large $k$.
The bound is conditional on everything preceding the group. A comparison
of the whole horizon at once would introduce the unbounded factor $N$.

Fix $d^{-1}\le\lambda\le1$. Call a stage unsuccessful if the crossing in
Lemma~\ref{lem:stopping} is missed, or if the maximum over its prefixes
of $\sum(U_t-1/2)$ exceeds $\lambda b M/2$. Transfer only the first
event by the group comparison. Under the actual law the second event
has conditional probability at most $\exp(-c_4\lambda^2 b^2 M)$ given
the past before the stage and all geometric variables. This follows by
stopping the exponential supermartingale for the centered uniforms at
the first crossing and optimizing its parameter. Since
$b\sqrt M\gtrsim k^{5/4}$, the probability is at most $e^{-c_5\sqrt k}$
for large $k$. Hence the expected fraction of unsuccessful stages is
$O(\lambda)$ by~\eqref{eq:stop}. On each successful stage the realized
regret is at least $\lambda b M/2$, by nonnegativity after crossing.
Markov's inequality gives
\begin{equation}\label{eq:tailstage}
 \PP(R_T<\lambda bT/8)\le C\lambda.
\end{equation}

There is also an exponential bound in $N$ at a fixed threshold.
Choose a small fixed $\lambda_0>0$ so the conditional miss probability
in~\eqref{eq:stop} is at most $1/100$ for large $k$.
In a group of $j\le J$ stages let $B_1$ count missed crossings and
$B_2$ count excessive uniform sums. In the auxiliary law, successive
conditioning gives $\EE e^{B_1}\le \exp((e-1)j/100)$, conditionally
on the past before the group. Transfer to the actual law at additive
cost $e^J k^{-11}$, giving an upper bound $e^{j/16}$ since $J=o(\log k)$
in the long schedule. Under the actual law $\EE e^{B_2}\le e^{j/16}$
by the uniform bound. By Cauchy--Schwarz and conditioning over groups,
$\EE\exp(\sum(B_1+B_2)/2)\le e^{N/16}$.
Thus the right side of~\eqref{eq:tailstage} at $\lambda_0$ can also be
taken to be $e^{-3N/16}$.

Finally, the minimum may be made unique. Add
$\epsilon |Y-x_*|^2/(4H^2)$ to each \emph{channel parameter},
including zero parameters on spare rounds with fresh uniforms in both
experiments. Use open-interval uniforms and $0<\epsilon\le(2dT)^{-4}$.
All parameters are at most $1/2$, and the physical Lipschitz bound
remains below $1/(8H)$. To transfer a regret event, conditioning
simultaneously on the uniforms and transcript would be invalid.
Instead simulate the same policy in the two laws on latent geometric
variables, seed and transcript. Their total variation distance is
$O(\epsilon\sqrt T)$ by~\eqref{eq:channel}--\eqref{eq:chain}.
At the same transcript, inverse uniforms differ by at most $\epsilon/2$
by monotonicity and $g_\theta'\ge1/2$. Hence the two regret statistics
differ by at most $T\epsilon/2$. Halve the threshold in
\eqref{eq:tailstage} to absorb this error. The added probability is
$O(d^{-4}T^{-7/2})$, absorbed also by an exponential in $N$ since
$N\le1+\log T$. This proves both tail assertions up to absolute constants.

In the short schedule $bT=s_0 H\sqrt k\,t^{3/4}$. In the long one
\[
 bT=s_0 H(k/r_*)\sqrt{Nt}\,P^{1/3},\qquad
 N\asymp 1+\log X/\ell_k,\quad P\asymp1+\min(\log X,\ell_k).
\]
Replacing $t_*$ by $T_c$ changes the comparison only by absolute factors because
their ratio is bounded above and below, and the two expressions agree
up to constants in the overlap. This proves Theorem~\ref{thm:prob}.
For any policy the supremum over deterministic sequences dominates
the average under this law. Taking $\lambda$ small and fixed in
\eqref{eq:tailstage} gives the asserted expectation lower bound.

\subsection{One block and independent fields}\label{sec:onegraph}
One block of the graph experiment also recovers the stochastic lower
rate in~\cite[Corollary~2]{Smooth}. We give the specialization to make
the difference between the two games explicit.
Use $H=R=1$, $m=P=1$, $n=T$, $a=1/8$, $Q=16$, and set
\[
 \tau=\min\{1/256,\max(\sqrt k\,T^{-1/4},k^{-1/3})\},\qquad
 b=s_0\min\{\tau,k/(\tau\sqrt T)\}.
\]
For sufficiently large $k$, $T b^2\tau^2\le s_0^2 k^2$ and
$T b^2 Q/\tau\le16s_0^2 k^2/\tau^3\le16s_0^2 k^3$.
The large $Q$ is harmless since $|y|\le1$, $J_1 y=y$,
$e(v)=0$ and the joint and radial walls are inactive. The auxiliary and actual fields
agree for the entire run when $|g_1|\in[1/2,2]$, under a coupling with
common uniforms. For $T\ge d^2$, $b\sqrt T\gtrsim k$ and the fixed-threshold
argument gives expected regret $\gtrsim bT$. Conditional on the matrix
and direction (including its length), the actual draws are i.i.d.\ with
a common minimum. The supremum over such laws dominates their average.
This step uses a mixture for the proof only.

For $T\le d^2$ or bounded $d$, the one-sign construction at the end of
Section~\ref{sec:weights} gives the required order. Consequently, even
in the restricted stochastic class,
\begin{equation}\label{eq:stationarylower}
 S_d^{\rm c}(T)\gtrsim\min\{T,\sqrt d\,T^{3/4},d^{4/3}\sqrt T\}.
\end{equation}
Conditioning on the entire sequence gives $S_d(T)\le A_d(T)$, also
within the restricted classes. This and the short upper bound give
the two short regimes of Theorem~\ref{thm:frontier}, using
\eqref{eq:stationarylower} also below $d^3$.

The unique-minimum refinement applies here too. Conditional on the
geometric variables or the one sign row, add
$\epsilon|Y-x_*|^2/4$ to each channel parameter. This preserves
the i.i.d.\ property and gives every draw the same unique minimizer.
Both original parameters are at most $1/4$, and both losses have
Lipschitz constant at most $1/32$ by the slope bounds above
and~\eqref{eq:scale}. The inverse-uniform argument above bounds the change in
expected regret by $T\epsilon/2+O(T^{3/2}\epsilon)$ uniformly in the policy.
Letting $\epsilon$ decrease to zero at fixed $d,T$ proves the same
minimax lower bounds with uniqueness imposed.

\section{A long-horizon upper bound on the ball}\label{sec:long}

This section proves the long-horizon oblivious upper bound of Theorem~\ref{thm:frontier}.
Its logarithm measures the excess of the horizon above $d^4$.
We use the information-ratio approach of Russo and Van Roy~\cite{RV}
and build on the finite-prior argument of
Lattimore~\cite[Theorem~2 and Appendix~A]{Lat}. Two
estimates are needed. A prior can give a rare outcome a large gain at
a distant point, so a single covariance normalization can be expensive.
We first normalize within groups of similar gains. To sum over rounds,
we keep the entropy of a coarse location and charge the remaining
uncertainty to motion of a conditional mean. The method uses finite
minimax and makes no computational claim.

\subsection{An integration formula for a finite cloud}\label{sec:cloud}
Let $u_i$ be points of a compact convex set $K$ in the open ball with
probabilities $\mu_i>0$. Write $u_i=m+Jv_i$ in their affine span, with
$\sum_i\mu_i v_i=0$, $\sum_i\mu_i v_i v_i^\top=I_k$ and
$|v_i|^2\le H_0$, where $k$ is the dimension of the span. These
coordinates are obtained by whitening. Take $H_0>0$. Let $\phi$ be standard Gaussian
measure in $\mathbb R^k$ and set
\[
 b_i=v_i/\sqrt{H_0},\quad l_i(s)=e^{b_i^\top s-|b_i|^2/2},\quad
 Q=\sum_i\mu_i l_i,\;\; \alpha_i=\mu_i l_i/Q,\;\;
 \bar v=\sum_i\alpha_i v_i,\quad Y=m+J\bar v .
\]
Thus $Y$ is the conditional mean of a point given a fictitious
observation of $b_i$ in standard Gaussian noise. It always lies in $K$.
Write $C_s=\sum_i\alpha_i(v_i-\bar v)(v_i-\bar v)^\top$, which is
positive definite for $k>0$. Define
\[
 A_i=\sqrt{H_0}\,C_s^{-1}(v_i-\bar v),\qquad
 \mathcal D U=\operatorname{div} U-s^\top U,\qquad
 W_i=Q-l_i+\mathcal D(l_i A_i).
\]
Then $(D_s Y) A_i=u_i-Y$ and $\sum\mu_i W_i=0$ by differentiation.
If $k=0$, take $Q=l_i=1$, $W_i=0$ and $Y$ the common point.

\begin{lemma}[Gaussian integration weights]\label{lem:weights}
For differentiable convex $h_i$ with bounded gradients on $K$ and
bounded measurable $h$,
\begin{align}
 \int Q\sum_i\mu_i h_i(Y)\,d\phi-\sum_i\mu_i h_i(u_i)
 &\le \int\sum_i\mu_i W_i(h_i(Y)-h(Y))\,d\phi,\label{eq:flow}\\
 \int\sum_i\mu_i W_i^2/Q\,d\phi &\le C H_0(k+1).\label{eq:flow2}
\end{align}
\end{lemma}
\begin{proof}
Add and subtract the average with densities $l_i$. By convexity the
difference $h_i(Y)-h_i(u_i)$ is at most $-A_i^\top\nabla_s h_i(Y)$.
Gaussian integration by parts gives~\eqref{eq:flow}. For this finite
cloud the densities, reciprocal minimum density and derivatives used
below grow at most exponentially in $|s|$ times a polynomial. This
also follows from the block inverse formula below, since
$\min_i l_i\ge e^{-|s|-1/2}$.

For the second estimate it is crucial to integrate the square of the
whole Gaussian divergence. For a smooth vector field $V$ of the
growth just described, two integrations by parts give
\[
 \int(\mathcal D V)^2\,d\phi
 =\int\big(|V|^2+\operatorname{tr}((DV)^2)\big)\,d\phi
 \le\int(|V|^2+\|DV\|_{\rm F}^2)\,d\phi .
\]
Indeed $\partial_j\mathcal D V=\mathcal D(\partial_j V)-V_j$.
Set $a_i=(1,v_i)$, let $P_0$ delete coordinate zero, and put
\[
 B_j=\sum_i\mu_i l_i^j a_i a_i^\top,\quad B=B_1,\quad
 U=B^{-1},\qquad B^{(r)}=\partial_{s_r}B .
\]
Since $B_0=I_{k+1}$, solving $Bc=a_i$ by its first row gives
$P_0Ua_i=Q^{-1}C_s^{-1}(v_i-\bar v)$, so
$l_i A_i=\sqrt{H_0}\,Q l_i P_0Ua_i$.

Here are the moment bounds needed to differentiate this expression.
Write $\operatorname{tr}_0=\operatorname{tr}/(k+1)$. For every fixed
real $j$ and integer $n\ge1$,
\[
 \int\operatorname{tr}_0 B_j^n\,d\phi\le C_{j,n},\qquad
 \int\operatorname{tr}_0 U^n\,d\phi\le C_n .
\]
In the eigenbasis of $B_j$ each diagonal entry is a convex combination
of the $l_i^j$. Apply scalar Jensen to the $n$th power and sum over
the eigenvectors \emph{before} integrating. The resulting weights
$\mu_i|a_i|^2/(k+1)$ are deterministic. For $U$ use the eigenbasis of
$B$ and Jensen for $x^{-n}$. Now
$\int l_i^t\,d\phi=\exp((t^2-t)|b_i|^2/2)$ and $|b_i|\le1$.
The same argument bounds all fixed positive moments of $Q$, and
$Q\ge e^{-1/2}$ by Jensen.

Define $\mathcal M(X)=\sum_r B^{(r)}X B^{(r)}$. Then
$\mathcal M(I)\preceq B_2$ since the matrix with rows $\sqrt{\mu_i}a_i^\top$
is an isometry, and the range projection between the diagonal
multipliers $l_i b_{ir}$ can be bounded by identity before summing $r$.
The $\mu$-average of $|l_i P_0Ua_i|^2$ is bounded by
$\operatorname{tr}(U^2 B_2)$. The corresponding sum of squared derivative
norms is at most twice this plus
$2\operatorname{tr}(U^2\mathcal M(U B_2 U))$, using
$\partial_r U=-U B^{(r)} U$. For positive semidefinite $X,Z$,
\[
 \operatorname{tr}(X\mathcal M(Z))
 \le\tfrac12\operatorname{tr}((X^2+Z^2)B_2).
\]
In eigenbases of $X$ and $Z$ apply $2ab\le a^2+b^2$ to their
eigenvalues with weights $\sum_r|e^\top B^{(r)}f|^2$.
For $X=U^2$, $Z=U B_2 U$ all resulting normalized traces have bounded
integral even after multiplication by $Q^2$. For example
\[
 \operatorname{tr}_0(Z^2 B_2)\le
 (\operatorname{tr}_0 Z^4\,\operatorname{tr}_0 B_2^2)^{1/2},\quad
 \operatorname{tr} Z^4\le\operatorname{tr}((U^2B_2^2U^2)^2)
 \le\operatorname{tr}(B_2^4 U^8).
\]
The middle inequality uses cyclicity and
$|\operatorname{tr}(D^4)|\le\|D^2\|_{\rm F}^2\le
\operatorname{tr}((D^\top D)^2)$ for $D=B_2U^2$; the last uses
$|\operatorname{tr}(E^2)|\le\operatorname{tr}(E^\top E)$ for
$E=B_2^2U^4$. Another trace Cauchy--Schwarz and ordinary H\"older
in the Gaussian integral suffice. As $|\nabla Q|\le Q$, the product
rule bounds the integrated mean square of $l_i A_i$ and of its
derivative by $C H_0(k+1)$. Apply the divergence identity and the
lower bound for $Q$ to obtain~\eqref{eq:flow2}.
\end{proof}

\paragraph{Obtaining bounded lengths.}
For vectors $w_i$ with positive probabilities $\nu_i$ we can choose
$0\le t_i\le1$ such that, with $M=\sum_i\nu_i t_i^2 w_iw_i^\top$,
\begin{equation}\label{eq:clip}
 t_i^2 w_i w_i^\top\preceq4d M,\qquad
 \sum_{t_i<1}\nu_i\le1/4 .
\end{equation}
Start with $t_i=1$ on the span of the vectors.
At each step, using the same old $M$ for every nonzero $w_i$, set
\[
 t_i\leftarrow\min\{1,\sqrt{4d/(w_i^\top M^{-1}w_i)}\}.
\]
Keep $t_i=1$ when $w_i=0$.
The weights and $M$ decrease weakly by induction. Each finite iterate
has positive weights. For each newly computed weight below one the
squared standardized length is $4d$ in the old metric, hence at least
$4d$ in the new one. Their total mass is at most $1/4$ by taking the
trace with the new inverse. The clipped sets increase and the matrix
inequalities pass to the limit, even if the span shrinks.

Use $w_i=x_i-z_0$ and $u_i=z_0+t_i w_i$, with probabilities $\nu_i/2$.
Place the other half at $z_0$. In coordinates about $z_0$ the second
moment is $M/2$ and the outer product of the mean is at most $M/4$.
The covariance thus dominates $M/4$, and the squared standardized
lengths after centering are at most $40d$ by~\eqref{eq:clip}.

\subsection{Accounting for the position inside a cell}\label{sec:cells}
Consider a finite prior on deterministic sequences and a fixed finite
set of comparison points in $K=(1-1/T)B$, $T\ge2$. Let $X$ be a best
comparison point on the realized sequence, with ties broken by index.
Partition the points into cells of diameter at most $h\le1$, $h>0$,
and let $I$ be the cell containing $X$. Conditional on any history,
write $f$ for today's random loss, $p_i=\PP(I=i)$, and set
\[
 x_i=\EE[X\mid I=i],\quad f_i=\EE[f\mid I=i],\quad
 g_i=\EE[f(X)\mid I=i],\quad c_i(y)=\EE[(X-x_i)f(y)\mid I=i].
\]
Ignore zero masses. Typically $g_i\ne f_i(x_i)$.
Put $F=\EE f$, $g=\EE f(X)$, $z_0\in\arg\min_K F$,
$D(y)=F(y)-g$, $r=D(z_0)$ and $\delta=h/\sqrt d$. Define
\[
 V(y)=\sum_i p_i(f_i(y)-F(y))^2,\qquad
 V_*(y)=V(y)+\delta^{-2}\sum_i p_i|c_i(y)|^2 .
\]

\begin{lemma}[Information at a given gain]\label{lem:information}
If $r\ge16\delta$ and $\rho=\max_K V_*/D$, then
\begin{equation}\label{eq:information}
 r\le C d^2\rho\left(1+\log_+\frac1{\sqrt d\,r}\right).
\end{equation}
\end{lemma}

\begin{proof}
The benefits $F(z_0)-g_i$ have mean $r$. Those below $r/2$ contribute
at most $r/2$. Group the rest in intervals $[b,2b)$ with $b=2^j r/2$,
$j\ge0$. Fix one group of mass $P>0$ and use weights $\nu_i=p_i/P$
within it. We prove
\begin{equation}\label{eq:groupbound}
 P b\le C\rho\min\{d^2,d/b^2\}.
\end{equation}

Write $R=1-1/T$. For $0<\epsilon<1$, denote smoothing of any field
$f$ by $f^\epsilon(y)=\EE_U f((1-\epsilon)y+\epsilon R U)$ with
density proportional to $(1-|U|^2)_+^2$. Denote the gradient score
by $S_\epsilon(U)=(1-\epsilon)4U/(\epsilon R(1-|U|^2))$.
By~\eqref{eq:moment} its total second moment is $O(d^2/\epsilon^2)$,
and each fixed unit projection has second moment $O(d/\epsilon^2)$
by symmetry. The missing part of the location contributes exactly
\begin{equation}\label{eq:covterm}
 \EE[(X-x_i)^\top\nabla f^\epsilon(y)\mid I=i]
 =\EE_U[S_\epsilon(U)^\top c_i((1-\epsilon)y+\epsilon R U)] .
\end{equation}

For the $d^2$ bound use $\epsilon=\delta$ and the clipped cloud just
constructed with anchor $z_0$. The anchor has field $F$ and comparison
point $z_0$. For real labels compare to $u'_i=z_0+t_i(X-z_0)$.
By convexity, contraction and~\eqref{eq:clip}, the average over the
augmented cloud of the conditional expected smoothed comparison
losses is at most
\[
 F(z_0)-3b/8+\tfrac12\sqrt{V(z_0)/P}+\delta .
\]
Indeed $\sum_i\nu_i t_i\ge3/4$ and
$f^\delta(u'_i)\le(1-t_i)f(z_0)+t_i f(X)+\delta$.
Set $G=\int Q F^\delta(Y)d\phi-F(z_0)\ge0$.
In~\eqref{eq:flow} take $h_i=f_i^\delta$ and $h=F^\delta$, including
the anchor with $h_i=h$. In its proof replace the comparator by $u'_i$
before conditional averaging. The tangent toward $u_i$ is unchanged.
The additional tangent term is the integral of~\eqref{eq:covterm}
with weights $-\mu_i l_i t_i$. Its absolute value is at most
\[
 \left(\EE|S_\delta|^2\int\sum_i\mu_i l_i^2/Q\,d\phi\right)^{1/2}
 \left(\int Q\sum_i\mu_i\EE_U|c_i((1-\delta)Y+\delta R U)|^2
             \,d\phi\right)^{1/2}
 \]
which is at most $C d\sqrt{\rho(r+G)/P}$ since $\int l_i^2\,d\phi\le e$, $Q\ge e^{-1/2}$ and the anchor
covariance is zero. Here the \emph{total} score moment is needed because
$c_i$ depends on the perturbation. Jensen bounds the mean square of
$f_i^\delta-F^\delta$ over the cloud and $Q\,d\phi$ by
$\rho(r+G)/(2P)$, using $V\le V_*\le\rho D$ at the perturbed plays.
This controls both the change to $F^\delta$ on the left and, by
\eqref{eq:flow2} with $H_0=40d$, the weighted term on the right.
Since $\delta\le b/8$ and $r\le2b$, we obtain
$G+b/4\le C d\sqrt{\rho(r+G)/P}$ and hence $Pb\le C d^2\rho$.

For the other bound take $\epsilon=b/4$ and minimize $F^\epsilon$
over $K$, at $y_0$, with value $F(z_0)+G'$. Compare directly to $X$.
The conditional expected difference between $f^\epsilon(y_0)$ and
$f(X)$ is at most
\[
 \epsilon+(\nabla f_i^\epsilon(y_0)-\nabla F^\epsilon(y_0))^\top(y_0-x_i)
 -\EE[(X-x_i)^\top\nabla f^\epsilon(y_0)\mid I=i] .
\]
We used the first-order inequality at $y_0$ toward $x_i$.
Average with $\nu_i$. The second term uses the score projected on
the fixed vectors $y_0-x_i$, of norm at most two. The last uses
\eqref{eq:covterm} and the total score moment. Changing the group mean
loss at $y_0$ to $F^\epsilon(y_0)$ as above gives
\[
 G'+3b/4\le C(1+\sqrt d/b+d\delta/b)\sqrt{\rho(r+G')/P}.
\]
As $\delta\le1/\sqrt d$, this proves~\eqref{eq:groupbound}.
Sum $2Pb$ using the first estimate up to $b=d^{-1/2}$ and the
geometric second estimate thereafter. The sum is at least $r/2$,
which proves~\eqref{eq:information}.
\end{proof}

\subsection{Paying once for each part of the location}\label{sec:pay}
Take a $T^{-2}$-net of $K$ for plays and comparisons. Contracting the
comparator into $K$ costs at most one in total. Each loss is
$T$-Lipschitz on $K$, by extending a chord by $1/T$ at either end and
bounding the resulting secant slope. Thus rounding costs at most one
more. Use a cover by balls of radius $h/2$ to form at most $(1+4/h)^d$
cells by the disjoint-ball volume bound. The learner uses only a bit
drawn with probability of success equal to the observed loss.

For a given finite prior play $z_0$ if $r<16\delta$.
Otherwise play a maximizer $y$ of $V_*/D$ with probability $r/D(y)$,
and $z_0$ otherwise, before rounding. The conditional expected excess
is at most $2r$ and the conditional mean of $V_*$ is at least $r\rho$.
By Lemma~\ref{lem:information} the squared conditional expected excess
in this second case is bounded by $C d^2(1+\log(1/h))$ times that mean.

At the rounded action $y'$, conditional on the history, the bit given
cell $i$ is Bernoulli with mean $f_i(y')$. By the binary divergence
bound used in~\eqref{eq:pinsker}, the expected decrease in cell entropy
is at least $2V(y')$. Indeed it is the weighted sum of the divergences
to the Bernoulli law of mean $F(y')$, obtained by expanding entropy
before and after observing the bit. Fresh action randomization by itself
is independent of the cell. For the remaining term disclose the cell
only in the analysis. Its conditional mean $x_i$ moves by
$c_i(y')/f_i(y')$ on a one and $-c_i(y')/(1-f_i(y'))$ on a zero,
with zero movement for a constant bit. The conditional expected squared
movement is at least $4|c_i(y')|^2$. Successive conditional means form
a martingale, so their expected squared increments sum to at most the
initial conditional variance, at most $h^2$. Hence
\[
 \sum_{t=1}^T \EE V_{*,t}(Y_t)\le C d\log(1+4/h)
\]
at rounded plays. Rounding changes $V$ by at most $4/T$, and each
$c_i$ of norm at most $h$ by at most $h/T$. The same sum bound therefore
holds before rounding, as the additional cost is at most $4+2d$.
Cauchy--Schwarz over histories and time bounds total expected regret by
\[
 C\big(1+Th/\sqrt d+d^{3/2}\sqrt T(1+\log(1/h))\big).
\]
Use $h=\min(1,d^2/\sqrt T)$. The case $T=1$ is immediate.

To remove the prior, partition the arrays of losses on the finite net
into finitely many cells of sup diameter $T^{-4}$ and retain one actual
sequence per nonempty cell. Mixtures over deterministic plans on the
finite action and bit tree form a compact convex polytope of risk
vectors on these representatives. Randomized rules are such mixtures
by presampling their decisions. If this polytope missed the lower
orthant ending at the proved bound, a strictly separating normal
oriented toward the polytope would be nonnegative and could be normalized
to a prior, a contradiction. For any omitted sequence couple its bits
to those of its representative by common uniforms. Up to a disagreement
the same actions are chosen, so the probability of disagreement is
at most $T^{-3}$. Changing the losses and the comparator on the net
costs at most $2T^{-3}$ on agreement, and disagreement costs at most
$2T$ times its probability. This proves the claimed minimax upper bound.

\section{The remaining transition}
At $T=d^4$, a single stage with $M\asymp T$ and $b\asymp d^{-1/2}$
requires $\tau\lesssim d^{-1/2}$ by~\eqref{eq:budgets}. Bounded slopes
then allow only a constant number of phases, so the first inequality
requires $Q\lesssim d^{-1/2}$. Our control of the common comparator
uses $Q\gtrsim\sqrt{\log d/d}$. This limits the construction.

For $T=d^4 L_d^a$ and fixed $a>-2/3$, the ratio
$\mathcal R_d(T)/(d^{3/2}\sqrt T)$ tends to zero. At
$T=T_c\exp((L_d\ell_d)^{1/3})$ it stays bounded away from zero.
Can every policy on the unit ball be forced to incur expected regret
of order $d^{7/2}$ already at $T=d^4$?

\clearpage
\appendix
\section{An elementary lower bound with explicit constants}\label{sec:lower}

In block $i$ an unknown unit vector $h_i$ specifies which actions have
small loss. The successive vectors are orthogonal. Our aim is to make
each new vector hard to estimate while ensuring that a fixed comparator
$x_*=\sum_i\alpha_i h_i$ attains all the minima.

A learner could amplify a small coefficient $\alpha_i$ by probing much
farther from zero. A radial penalty stops this, but it may also penalize
$x_*$ because of its later coordinates. Cutting a cap from the dual ball
removes the penalty at $x_*$. The position of the cap depends on future
directions, so we must control what the learner can infer about them.

We first analyze an auxiliary experiment with an uncut radial penalty.
We then estimate the relative entropy between the two joint laws.
The contribution of a cap hit to this entropy is quadratic in the loss
amplitude. At fixed $d$ this square is of order $1/T$ for large $T$.
We can therefore tolerate occasional hits, even for an arbitrarily
long interaction.

The following proposition separates these two arguments from the choice of
coordinates. Fix integers $d\ge4096$, $T\ge1$ and
$1\le m\le\min\{T,d/2\}$. For positive weights $\alpha_1,\ldots,\alpha_m$
with $\sum_i\alpha_i^2\le1$, set
\begin{equation}\label{eq:parameters}
 a=\min_i\alpha_i,\qquad p_*=d-m+1,\qquad R_i^2=\sum_{j>i}\alpha_j^2,
 \qquad \delta=\max_i\delta_i,
\end{equation}
where $R_i\ge0$ and
\begin{equation}\label{eq:delta}
 \delta_i=\begin{cases}
 \exp\!\left(-p_*\alpha_i^2/(2R_i^2)\right),&R_i>0,\\
 0,&R_i=0.
 \end{cases}
\end{equation}

\begin{proposition}[Weighted blocks]\label{prop:weighted}
Under these conditions, if $a\ge d^{-1}$ and $\delta\le(2d)^{-16}$, then
there is a distribution over complete sequences of convex $[0,1]$-valued, $1/8$-Lipschitz losses with a common minimizer. Under this one law every policy has
\begin{equation}\label{eq:weighted}
 \EE R_T\ \ge\ \frac{10^{-4}}{12}\min\{aT,\ d\sqrt{mT}\}.
\end{equation}
\end{proposition}

For large $T$ each block contributes on the scale $d\sqrt{T/m}$.
We would like to take $m$ proportional to $d$. This is possible
because~\eqref{eq:delta} compares $\alpha_i^2$ to the \emph{remaining}
squared mass. We prove Proposition~\ref{prop:weighted} in
Sections~\ref{sec:construction}--\ref{sec:transfer} and then choose
the weights in Section~\ref{sec:weights}.

For example, equal weights with $\alpha_i^2=1/m$ give a first tail
ratio $\alpha_1^2/R_1^2=1/(m-1)$ when $m>1$. For $m$ proportional
to $d$, the first exponential in~\eqref{eq:delta} then stays bounded
away from zero. With $\alpha_i^2=q(1-q)^{i-1}$ the corresponding ratio
in \emph{every} nonfinal block is at least $q/(1-q)$. Taking $q$ of
order $\log d/d$ now makes all these exponentials small. The cost of
this choice is visible in the other parameter in~\eqref{eq:weighted},
the smallest coordinate $a$.

\newpage
\subsection{One comparator for all the blocks}\label{sec:construction}

Split the rounds into $m$ deterministic consecutive blocks whose lengths
differ by at most one. Write $i(t)$ for the block containing round $t$. Define
\begin{equation}\label{eq:scale}
 \gamma=10^{-4}\min\{a,\ d\sqrt{m/T}\}.
\end{equation}
Draw independent uniform sign rows $\sigma_i\in\{-1,1\}^{p_i}$,
$p_i=d-i+1$, and independent $U_t\sim\operatorname{Unif}[0,1]$, all mutually
independent and independent of the learner's seed. All draws take place before
the first action.

\subsubsection{The frame and the support function}

Starting with $B_1=I_d$, let $B_i$ have orthonormal columns spanning the
orthogonal complement of $h_1,\ldots,h_{i-1}$ and put
\begin{equation}\label{eq:axes}
 h_i=B_i\frac{\sigma_i}{\sqrt{p_i}},\qquad
 P_i=B_i B_i^\top=I_d-\sum_{j<i} h_jh_j^\top .
\end{equation}
Use a deterministic basis at each of the finitely many prefixes, for example
Gram--Schmidt on projected coordinate vectors in order, skipping zeros.

The $h_i$ form an orthonormal
frame generated from independent sign rows. The axes are dependent.
In particular,
\begin{equation}\label{eq:comparator}
 x_*=\sum_{j=1}^m\alpha_j h_j\in B,\qquad
 \ip{h_i}{x_*}=\alpha_i,\qquad x_i=P_ix_*=\sum_{j\ge i}\alpha_jh_j .
\end{equation}
Indeed $\norm{x_*}^2=\sum_j\alpha_j^2$. All comparisons use the single point $x_*$.

For block $i$ define a truncated dual ball and its support function by
\begin{equation}\label{eq:cap}
 \mathcal C_i=\{u:\norm{u}\le1,\ \ip{u}{x_i}\le 2\alpha_i\},\qquad
 S_i(w)=\sup_{u\in\mathcal C_i}\ip{u}{w}.
\end{equation}
The learner's domain is still $B$. The actual normalized loss $F_i$ and
its auxiliary, or null, counterpart $F_i^0$ are
\begin{align}
 F_i(y)&=\max\left\{0,\ 1-\frac{\ip{h_i}{y}}{\alpha_i},\;
                   \frac{2S_i(P_i y)}{\alpha_i}-4\right\},\label{eq:actual}\\
 F_i^0(y)&=\max\left\{0,\ 1-\frac{\ip{h_i}{y}}{\alpha_i},\;
                   \frac{2\norm{P_i y}}{\alpha_i}-4\right\}.\label{eq:null}
\end{align}
Only the former uses rows later than $i$.

\begin{lemma}[Geometry]\label{lem:geometry}
Both functions are convex and $2/\alpha_i$-Lipschitz on $B$, with
\begin{equation}\label{eq:range}
 0\le F_i(y)\le F_i^0(y)\le 2/\alpha_i,\qquad F_i(x_*)=0.
\end{equation}
If they differ at $y$, then $P_i y\ne0$ and
\begin{equation}\label{eq:switch}
 \left\langle\frac{P_i y}{\norm{P_i y}},x_i\right\rangle>2\alpha_i.
\end{equation}
At each fixed $y$ with $r=\norm{P_i y}/\alpha_i\ge5$, the value $F_i^0(y)$
equals $2r-4$ for every choice of the current sign row.
\end{lemma}

\begin{proof}
The support function is a supremum of linear functions with slopes in the unit
ball, so it is convex and $1$-Lipschitz. Since $0\in\mathcal C_i\subseteq B$,
$0\le S_i(w)\le\norm{w}$. If $w\ne0$ and $w/\norm{w}\in\mathcal C_i$, this
unit vector attains the upper bound. At $w=0$ equality is automatic. This
proves~\eqref{eq:switch}. Moreover,
\[
 S_i(x_i)=\min\{\norm{x_i},2\alpha_i\},
\]
by taking the largest feasible multiple of $x_i/\norm{x_i}$. Together
with~\eqref{eq:comparator}, this gives $F_i(x_*)=0$.

Linear composition with $P_i$ and pointwise maxima preserve convexity and
give the asserted Lipschitz constants. Since
$|\ip{h_i}{y}|\le\norm{P_i y}\le1$ and $\alpha_i\le1$, the affine term is
at most $1+1/\alpha_i\le2/\alpha_i$. The remaining terms also satisfy the
upper bound in~\eqref{eq:range}. Finally $2r-4\ge1+r$ for $r\ge5$, so the
radial term in~\eqref{eq:null} dominates even the largest possible affine term.
\end{proof}

\subsubsection{Bounded losses and the static benchmark}

For $s\in[0,1/2]$ write $g_s(u)=u+su(1-u)$ and let $\nu_s$ be the law
of $g_s(U)$ for a uniform $U$ on $[0,1]$. Our actual loss at time $t$ is
\begin{equation}\label{eq:loss}
 f_t(y)=g_{\gamma F_{i(t)}(y)}(U_t)
       =U_t+\gamma U_t(1-U_t)F_{i(t)}(y).
\end{equation}
The same $U_t$ defines the function on the entire ball. Since $\gamma\le a/4$,
both $\gamma F_i$ and $\gamma F_i^0$ lie in $[0,1/2]$. The map $g_s$ fixes
the endpoints and $1/2\le g_s'(u)=1+s(1-2u)\le3/2$. Thus for \emph{every}
realization $f_t$ is $[0,1]$-valued. Its coefficient of $F_i$ is nonnegative
and at most $\gamma/4$, so it is convex and $\gamma/(2\alpha_i)\le1/8$
is a Lipschitz bound.

For each realization, including endpoint values of the uniforms,
\begin{equation}\label{eq:minimum}
 \min_{x\in B}\sum_{t=1}^T f_t(x)
 =\sum_{t=1}^T f_t(x_*)=\sum_{t=1}^T U_t
 =\sum_{t=1}^T\min_{x\in B} f_t(x).
\end{equation}
The common baseline need not be small. Subtracting it leaves
$R_T=\gamma\sum_t U_t(1-U_t)F_{i(t)}(Y_t)$. Conditional on all sign rows,
the seed and the past uniforms, $Y_t$ is fixed while $U_t$ is still uniform.
Since $\int_0^1 u(1-u)\,du=1/6$, we have
\begin{equation}\label{eq:regret}
 \EE R_T=\frac{\gamma}{6}\,\EE_{\PP}\sum_{t=1}^T F_{i(t)}(Y_t),
\end{equation}
where $\PP$ is the actual law defined next. The auxiliary value
$F_i^0(x_*)=\max\{0,2\norm{x_i}/\alpha_i-4\}$ can be positive. We will
never compare regrets computed with two different minimizers.

\subsubsection{Two transcript laws}

Use the same policy and prior in two experiments. Under $\PP$ the learner
observes~\eqref{eq:loss} at $Y_t$. Under $\QQ$ replace $F_i$ by $F_i^0$
there. These are joint laws of the sign rows, the learner's seed, the actions
and the observed scalar values. They do \emph{not} include the $U_t$.
Conditioning also on these uniforms would turn the conditional feedback laws
into point masses that need not coincide.

\subsection{Estimating one direction in the null experiment}\label{sec:null}

Under $\QQ$, the history on entering block $i$ is a function of the seed,
earlier rows and earlier uniforms. Conditional on the seed, the earlier rows
and this history, $\sigma_i$ is still uniform and the uniforms in the block
are fresh. We make no such assertion under $\PP$. First we quantify how
quickly a policy can correlate its queries with a fresh sign row.

\begin{lemma}[Adaptive sign estimation]\label{lem:signs}
Let $\sigma$ be uniform on $\{-1,1\}^p$, and let $\sigma^{(j)}$ flip its
$j$th coordinate. A policy makes $n$ adaptive queries with feedback of
conditional law $\nu_{s_\sigma(y)}$ at query $y$ given the row, seed and
history. The seed is independent of $\sigma$. Suppose a common feature map
$v$ into $\RR^p$ satisfies, for all $y,\sigma,j$,
\begin{equation}\label{eq:flip}
 \norm{v(y)}\le B,\qquad
 |s_\sigma(y)-s_{\sigma^{(j)}}(y)|\le\frac{L}{\sqrt p}|v_j(y)|.
\end{equation}
If $W$ is a common function of the seed and the $n$ query--feedback pairs with $\norm{W}\le C$,
then
\begin{equation}\label{eq:correlation}
 \left|\EE\left\langle\frac{\sigma}{\sqrt p},W\right\rangle\right|
 \le \sqrt{54}\,LBC\,\frac{\sqrt n}{p} .
\end{equation}
The statement applies conditionally whenever the uniform row, independent
randomization and stated conditional feedback laws are preserved.
\end{lemma}

\begin{proof}
Let $Q_\sigma$ be the law of just the seed and these pairs given the row. Write
$\operatorname{av}_\sigma$ for the uniform average over rows. By
\eqref{eq:channel}, \eqref{eq:chain} and~\eqref{eq:flip},
\[
 \KL{Q_\sigma}{Q_{\sigma^{(j)}}}
 \le \frac{54L^2}{p}\,\EE_{Q_\sigma}\sum_{k=1}^n v_j(Y_k)^2 .
\]
For every neighbor the expectation is under the \emph{same} numerator law
$Q_\sigma$. Summing before bounding the squared features gives
\begin{equation}\label{eq:sumkl}
 S:=\sum_{j=1}^p\operatorname{av}_\sigma\KL{Q_\sigma}{Q_{\sigma^{(j)}}}
 \le \frac{54L^2B^2n}{p}.
\end{equation}

For a scalar statistic $V$ we will use the second-moment estimate
\begin{equation}\label{eq:hellinger}
 |\EE_P V-\EE_Q V|
 \le\sqrt{2(\EE_P V^2+\EE_Q V^2)}\sqrt{\KL{P}{Q}}.
\end{equation}
Indeed, for densities $b,c$, apply Cauchy--Schwarz to
$V(\sqrt b+\sqrt c)(\sqrt b-\sqrt c)$. The first squared factor integrates
to at most $2(\EE_P V^2+\EE_Q V^2)$, and
$\int(\sqrt b-\sqrt c)^2\le\KL{P}{Q}$ by applying $-\log z\ge1-z$
to $z=\sqrt{c/b}$ and integrating against $2b$.

Pair each row with its flip to write
\[
 \EE\left\langle\frac{\sigma}{\sqrt p},W\right\rangle
 =\frac{1}{2\sqrt p}\sum_{j=1}^p\operatorname{av}_\sigma
 \sigma_j\big(\EE_{Q_\sigma}W_j-\EE_{Q_{\sigma^{(j)}}}W_j\big).
\]
Apply~\eqref{eq:hellinger} and then Cauchy--Schwarz over $j$ and $\sigma$.
The sum of the second-moment terms is
\[
 \sum_j\operatorname{av}_\sigma 2\big(\EE_{Q_\sigma}W_j^2+
 \EE_{Q_{\sigma^{(j)}}}W_j^2\big)
 =4\operatorname{av}_\sigma\EE_{Q_\sigma}\norm{W}^2\le4C^2,
\]
since each flip permutes the rows. The absolute correlation is thus at most
$C\sqrt{S/p}$, proving~\eqref{eq:correlation} by~\eqref{eq:sumkl}.
\end{proof}

\subsubsection{The radial term limits informative queries}

Fix a block $i$ and condition as at the start of this section. Both $P_i$ and
$B_i$ are now fixed. Put
\begin{equation}\label{eq:feature}
 v_i(y)=\begin{cases}
 B_i^\top P_i y/\alpha_i,&\norm{P_i y}\le5\alpha_i,\\
 0,&\norm{P_i y}>5\alpha_i .
 \end{cases}
\end{equation}
We have $\norm{v_i(y)}\le5$ and, writing $F^0_{i,\sigma}$ for the null
function with current row $\sigma$,
\begin{align}
 F^0_{i,\sigma}(y)&\ge1-\left\langle\frac{\sigma}{\sqrt{p_i}},v_i(y)\right\rangle,
 \label{eq:affine}\\
 |\gamma F^0_{i,\sigma}(y)-\gamma F^0_{i,\sigma^{(j)}}(y)|
 &\le \frac{2\gamma}{\sqrt{p_i}}\,|v_{i,j}(y)| .\label{eq:localflip}
\end{align}
Inside the indicated radius, use the affine branch and the fact that a maximum
is $1$-Lipschitz in that branch. Outside it, Lemma~\ref{lem:geometry} gives
the same value for both rows, at least $6$.

For time $t$ in block $i$, take $n$ to be the number of observations in this
block \emph{before} time $t$. Apply Lemma~\ref{lem:signs} to just this prefix
with $W=v_i(Y_t)$, $L=2\gamma$, $B=C=5$. This does not compare subsequent
blocks, whose projectors could change under a sign flip. Since $p_i\ge d/2$
and $n\le\lceil T/m\rceil\le2T/m$, averaging the conditional estimate gives
\begin{align*}
 \left|\EE_{\QQ}\left\langle\frac{\sigma_i}{\sqrt{p_i}},v_i(Y_t)\right\rangle\right|
 &\le50\sqrt{54}\,\frac{\gamma\sqrt n}{p_i}
 \le 100\sqrt{108}\cdot10^{-4}<\tfrac14 .
\end{align*}
By~\eqref{eq:affine}, including at the first action of a block,
\begin{equation}\label{eq:nullcost}
 \EE_{\QQ} F_{i(t)}^0(Y_t)\ge\tfrac34\qquad(1\le t\le T).
\end{equation}

\begin{remark}[Masking at a fixed history]
The zero difference in~\eqref{eq:localflip} at a large radius concerns the
feedback kernel at a \emph{fixed history and action}. For example, in a first
block of length at least two with $\alpha_1\le1/6$, query $\alpha_1 e_1$.
The null parameter is $\gamma(1-\sigma_{11}/\sqrt d)$. Next play
$5\alpha_1 e_1$ if the observation exceeds $1/2$, and $6\alpha_1 e_1$
otherwise. The two conditional parameters are $6\gamma$ and $8\gamma$,
but the probability of selecting the first depends on $\sigma_{11}$ since
$g_s(u)$ increases strictly in $s$ for $0<u<1$. The marginal second
observation can therefore depend on the sign. It contributes no additional
divergence at a given history.
\end{remark}

\subsection{Controlling what the caps reveal}\label{sec:transfer}

The null law allowed us to start each block with a fresh row. In the actual
experiment, earlier observations can convey information about that row.
We bound the cost of this discrepancy under the null law, where a query may
depend on the current row but cannot exploit rows not yet used.

\begin{lemma}[A cap at a predictable query]\label{lem:rare}
For each $t$ in block $i$,
\begin{equation}\label{eq:rare}
 \QQ\big(F_i(Y_t)\ne F_i^0(Y_t)\big)\le\delta_i .
\end{equation}
\end{lemma}

\begin{proof}
Under $\QQ$ condition on the rows through $i$, the seed and the history up to
the choice of $Y_t$. Denote this information by $\mathcal H$. It fixes $Y_t$
and leaves the future sign rows independent and uniform, because the null
history uses only the prefix of rows, the seed and past uniforms. If
$P_iY_t=0$ the functions agree. Otherwise put $u=P_iY_t/\norm{P_iY_t}$.
By~\eqref{eq:switch}, a discrepancy implies
\begin{equation}\label{eq:margin}
 \left\langle u,\sum_{j>i}\alpha_j h_j\right\rangle
 > 2\alpha_i-\alpha_i\ip{u}{h_i}\ge\alpha_i .
\end{equation}
Thus even perfect alignment with the current axis cannot by itself cause
a discrepancy. If $R_i=0$, the event is impossible.

For $j>i$, reveal rows $i+1,\ldots,j-1$ before row $j$ and denote the
enlarged information by $\mathcal H_{j-1}$. This fixes $B_j$. For $s>0$,
\begin{align*}
 \EE_{\QQ}\!\left[\exp(s\alpha_j\ip{u}{h_j})\mid\mathcal H_{j-1}\right]
 &=\prod_{\ell=1}^{p_j}\cosh\!\left(
       \frac{s\alpha_j(B_j^\top u)_\ell}{\sqrt{p_j}}\right)\\
 &\le \exp\!\left(\frac{s^2\alpha_j^2\norm{B_j^\top u}^2}{2p_j}\right)
 \le \exp\!\left(\frac{s^2\alpha_j^2}{2p_*}\right).
\end{align*}
Here $\log\cosh z\le z^2/2$ follows by integrating $\tanh z\le z$ for
$z\ge0$ and using symmetry. Iterating conditional expectations bounds the
conditional moment generating function of the left side of~\eqref{eq:margin}
given $\mathcal H$ by $\exp(s^2R_i^2/(2p_*))$. For $R_i>0$, exponential
Markov with $s=p_*\alpha_i/R_i^2$ gives~\eqref{eq:rare} after averaging.
\end{proof}

\subsubsection{Comparing the entire interaction}

In~\eqref{eq:chain}, take the initial variables to be all sign rows and the
seed, and use $\QQ$ as the first law. Conditional on these variables and the
history, both feedback laws have positive densities on $[0,1]$. With $i=i(t)$
inside each sum, we obtain
\begin{align}
 \KL{\QQ}{\PP}
 &=\sum_{t=1}^T\EE_{\QQ}\KL{\nu_{\gamma F_i^0(Y_t)}}{\nu_{\gamma F_i(Y_t)}}
 \notag\\
 &\le54\gamma^2\sum_{t=1}^T\EE_{\QQ}\big(F_i^0(Y_t)-F_i(Y_t)\big)^2
 \le\frac{216\gamma^2 T\delta}{a^2} .\label{eq:joint}
\end{align}
For the last inequality we used~\eqref{eq:range} and~\eqref{eq:rare} after
averaging over the future rows. We take $\QQ$ first because the
predictability in Lemma~\ref{lem:rare} was proved only under $\QQ$.
There is no union bound over rounds. Even when $T\delta$ is large,
\begin{equation}\label{eq:energy}
 \gamma^2 T\le10^{-8}d^2m\le10^{-8}d^3 .
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:weighted}]
Define on the common joint space
\[
 G=\frac1T\sum_{t=1}^T F_{i(t)}(Y_t),\qquad
 G^0=\frac1T\sum_{t=1}^T F_{i(t)}^0(Y_t).
\]
Both lie in $[0,2/a]$. Under $\QQ$, equations~\eqref{eq:nullcost}
and~\eqref{eq:rare} give
$\EE_{\QQ}G\ge\EE_{\QQ}G^0-2\delta/a\ge3/4-2\delta/a$.
Now hold $G$ fixed and change the law. By~\eqref{eq:pinsker}
and~\eqref{eq:joint} we get
\begin{equation}\label{eq:transfer}
 \EE_{\PP}G\ge\frac34-\frac{2\delta}{a}
             -\frac{2\sqrt{108}\,\gamma\sqrt{T\delta}}{a^2} .
\end{equation}
By~\eqref{eq:energy}, $a\ge d^{-1}$ and $\delta\le(2d)^{-16}$, the two
subtracted terms sum to at most
\[
 2d(2d)^{-16}+2\sqrt{108}\cdot10^{-4}d^{7/2}(2d)^{-8}<\tfrac14 .
\]
Consequently $\EE_{\PP}G\ge1/2$ and~\eqref{eq:regret} gives
$\EE R_T\ge\gamma T/12$. This equals the right side of~\eqref{eq:weighted}.

The distribution in~\eqref{eq:loss} does not depend on the policy. For each
randomized policy, the supremum of its seed-averaged regret over deterministic
oblivious sequences dominates the average under this distribution. Taking the
infimum over policies therefore gives the same lower bound on $\Reg$.
It is the \emph{law}, not one deterministic sequence, that works for all
policies. The law may depend on the parameters, including the horizon.
\end{proof}

\begin{remark}[Why the horizon need not be bounded]
The estimate in~\eqref{eq:rare} is for one query, not a guarantee that the two
experiments agree at every round. For fixed weights and sufficiently large $T$,
doubling $T$ doubles the number of terms in~\eqref{eq:joint} but halves
$\gamma^2$. Thus the upper bound on divergence stays fixed while the lower
bound $\gamma T/12$ grows by $\sqrt2$.
\end{remark}

\subsection{Choosing the comparator coordinates}\label{sec:weights}

\begin{proof}[Proof of Theorem~\ref{thm:main} (geometrically decreasing weights)]
Set
\begin{equation}\label{eq:geometric}
 q=\frac{64\log(2d)}{d},\qquad
 m=\left\lfloor\frac{\eta d}{128}\right\rfloor,\qquad
 \alpha_i^2=q(1-q)^{i-1}\quad(1\le i\le m).
\end{equation}
For $d\ge4096$, $0<q\le1/2$ since $\log(2d)/d$ decreases in this range.
As $\eta d\ge256$, we have $\eta d/256\le m\le\min\{d/2,T\}$.
The total squared mass is $1-(1-q)^m\le1$, and
\[
 R_i^2=(1-q)^i-(1-q)^m\le(1-q)^i\le\alpha_i^2/q .
\]
For every nonempty tail this yields
$p_*\alpha_i^2/(2R_i^2)\ge dq/4=16\log(2d)$. For the empty tail
$\delta_i=0$ by definition. Thus $\delta\le(2d)^{-16}$.

The price of this decay is the small last coordinate. Since
$\log(1-q)\ge-2q$ on $[0,1/2]$, $2qm\le\eta\log(2d)$ and
$64\log(2d)\ge 2^\eta$, it satisfies
\begin{equation}\label{eq:last}
 a^2=q(1-q)^{m-1}\ge q e^{-2qm}\ge q(2d)^{-\eta}
 \ge d^{-1-\eta}\ge d^{-2}.
\end{equation}
The horizon assumption gives
\[
 \frac{d^2m}{T}\le\frac{d^3}{d^{4+\eta}}=d^{-1-\eta}\le a^2.
\]
Hence $\gamma=10^{-4}d\sqrt{m/T}$ and $\gamma^2T=10^{-8}d^2m$ for the
entire claimed range of $T$. Proposition~\ref{prop:weighted} gives
\[
 \Reg\ge\frac{10^{-4}}{12}d\sqrt{mT}
 \ge\frac{10^{-4}}{12}d\sqrt{\frac{\eta dT}{256}}
 =\frac{10^{-4}}{192}\sqrt\eta\,d^{3/2}\sqrt T .\qedhere
\]
\end{proof}

\begin{proof}[Proof of~\eqref{eq:all} (equal weights)]
Put $M=d/(64\log(2d))$, $b=\sqrt T/d$ and take
\begin{equation}\label{eq:equal}
 m=\min\{\lfloor M\rfloor,\max\{1,\lfloor b\rfloor\}\},
 \qquad \alpha_i=1/\sqrt m .
\end{equation}
Since $d\ge4096$, $1\le M\le d/2$. We have $1\le m\le\min\{d/2,T\}$,
$a\ge d^{-1}$ and total squared mass one. Whenever $i<m$,
$\alpha_i^2/R_i^2=1/(m-i)\ge1/m$, so $\delta_i\le e^{-d/(4m)}\le(2d)^{-16}$.
The last tail is empty. The minimum in~\eqref{eq:weighted} becomes
\[
 \min\left\{T/\sqrt m,\ d\sqrt{mT}\right\}.
\]
If $b\le1$ then $m=1$ and this minimum is $T$. Otherwise
$\min\{M,b\}/2\le m\le b$, so it equals $d\sqrt{mT}$, at least
\[
 \frac{1}{\sqrt2}\min\left\{\sqrt d\,T^{3/4},\quad
        \frac{d^{3/2}\sqrt T}{8\sqrt{\log(2d)}}\right\}.
\]
Substitution in~\eqref{eq:weighted} proves~\eqref{eq:all}.
\end{proof}

The logarithm arises because in the first few blocks equal coordinates leave
almost all the squared mass in their tails. In~\eqref{eq:geometric} each block
instead uses a fixed fraction of the remaining budget. The factor $\sqrt\eta$
in~\eqref{eq:main} records how many such blocks fit before the loss scale would
be limited by the smallest coordinate. The argument does not give the same
constant at $T=d^4$ by sending $\eta$ to zero.

\begin{proof}[Proof of~\eqref{eq:transition} and~\eqref{eq:fourth}]
Keep $q=1/M$ and the geometric weights in~\eqref{eq:geometric}, but
let the excess horizon determine the number of blocks by
\[
 m=\left\lfloor\min\{d/128,\ M(1+\log z)/4\}\right\rfloor .
\]
Here $z\ge1$, $M\ge4$ and $T=(dMz)^2$, so $1\le m\le\min\{d/2,T\}$.
The same tail argument gives $\delta\le(2d)^{-16}$. With $x=m/M$,
\[
 x e^{2x}\le\tfrac14 e^{1/2}(1+\log z)\sqrt z\le z^2,
\]
where $1+\log z\le z$. Therefore
$a^2\ge e^{-2x}/M\ge x/(Mz^2)=d^2m/T$. Also $2x\le\log(2d)$,
so $a^2\ge1/(2dM)\ge d^{-2}$. Rounding down loses at most a factor
two in $m$. Proposition~\ref{prop:weighted} now gives~\eqref{eq:transition}.
At $T=d^4$ we have $z=64\log(2d)$ and the minimum under the square
root is of order $d\log\log d/\log d$. This proves~\eqref{eq:fourth}.
\end{proof}

\paragraph{What tuning the weights can achieve.}
The gain over equal weights at $T=d^4$ is of order $\sqrt{\log\log d}$.
The remaining logarithmic gap in this argument cannot be closed by
changing weights alone in Proposition~\ref{prop:weighted}. Indeed, write
$m_{\rm eff}=\min\{m,d^2a^2\}$, so the minimum in~\eqref{eq:weighted}
is $d^3\sqrt{m_{\rm eff}}$. The tail condition forces
$\alpha_i^2\ge\lambda R_i^2$ with $\lambda=32\log(2d)/p_*$.
Put $k=\lceil1/\lambda\rceil=\Theta(d/\log d)$. If $m_{\rm eff}\ge k$,
the last $k$ squares sum to at least $ka^2$, and each preceding square
increases the running sum by a factor of at least $1+\lambda$. Hence
\[
 1\ge ka^2(1+\lambda)^{m-k}
   \ge (k^2/d^2)(1+\lambda)^{m_{\rm eff}-k} .
\]
Taking logs gives $m_{\rm eff}=O(d\log\log d/\log d)$, also immediate
when $m_{\rm eff}<k$. This argument limits only what~\eqref{eq:weighted} can yield.

\paragraph{Small dimensions and a stationary special case.}
With one block and $\alpha_1=1$ the proof needs no dimension cutoff. The
support is uncut, $\PP=\QQ$, $p_1=d$, and the sign estimate directly gives
$\EE R_T\ge10^{-4}\min\{T,d\sqrt T\}/12$. Conditional on the one sign
row, these losses are i.i.d. The supremum over laws dominates the sign
average, so this lower bound applies also to $S_d(T)$. In particular both
games have order $T$ for $T\le d^2$. For $d<4096$, the third entry of
the minimum in~\eqref{eq:all} is at most $\sqrt{4096/\log 2}\,d\sqrt T$.
Thus the three-term bound extends to every dimension with a smaller
absolute coefficient.

\section{Stochastic optimization by cost reduction}\label{sec:stages}

Let $f$ be the convex mean, $f_* =\inf_B f$, and call $f(x)-f_*$ the cost
of a play. In Sections~\ref{sec:stages}--\ref{sec:pseudoregret} we use
an internal read in $[0,1]$ whose law conditional on $\mathcal G_t$ is a
fixed kernel at $Y_t$ of mean $f(Y_t)$. For i.i.d. fields the observation
itself works by independence. For the scalar oracle in
Theorem~\ref{thm:stoch}, draw a fresh independent uniform $U_t$ \emph{after}
observing $Z_t$ and use only $\widehat Z_t=\mathbf{1}\{U_t\le Z_t\}$ in the policy.
Then
\[
 \PP(\widehat Z_t=1\mid\mathcal G_t)
 =\EE[\PP(U_t\le Z_t\mid\mathcal G_t,Z_t)\mid\mathcal G_t]
 =\EE[Z_t\mid\mathcal G_t]=f(Y_t).
\]
This fixes the entire conditional law of the bit without another play or
any change to the paid loss. We write $Z$ for the internal read in either
case.

The kernel identity persists at a random play index $\tau$ chosen before
its read by splitting according to $\{\tau=t\}\in\mathcal G_t$. Iterating with
fresh coins gives the same law for a restarted procedure at fixed input,
regardless of how many plays preceded it. Conditioning only on public
history and the query is insufficient because projection can hide a Gaussian
radius that still enters the score. In particular, at a play $Y_t=\pi X$
below, $\mathcal G_t$ includes both $X$ and its generating Gaussian $W$.
For any integrable score $H$ measurable there,
$\EE[HZ\mid\mathcal G_t]=H f(\pi X)$.
Computation on known functions, including Gaussian integration and convex
projection, is free in this model. We bound the number and cost of plays.

\begin{lemma}[One stage]\label{lem:stage}
Given $0<G\le1$ and $c\in B$ of cost at most $G$, one can return a point
of expected cost $O(G)$ whose cost is at most $G/2$ with probability at
least $2/3$. The expected sum of costs of all plays used is at most
$\widetilde O(d^{17/6}/G)$.
\end{lemma}

We prove the lemma through Section~\ref{sec:loop}. Use the scales
\begin{equation}\label{eq:scales}
L=C_0\log(ed/G),\quad h=d^{1/6}G/100,\quad
\kappa=1000d^{1/6},\quad R=\sqrt d,\quad D=dL^6,\quad K=\lceil D/R\rceil .
\end{equation}
Here and below tilde hides only fixed powers of $L$, and $C_0$ is a
sufficiently large absolute constant. If $G>d^{-1/6}$, play the algorithm
of Section~\ref{sec:short} for $\lceil(100\sqrt d/G)^4\rceil$ rounds and return the
average play. In the proof of Section~\ref{sec:short} the gradient estimate still has
the required conditional expectation for the mean $f$, and the second moment
bound is unchanged. Comparing to a fixed mean comparator and taking the
infimum gives expected cost at most $.04G$ for the output and
$O(d^2/G^3)=O(d^{7/3}/G)$ total cost, enough by Markov's inequality.
Henceforth $G\le d^{-1/6}$, so $h\le.01$.

\paragraph{Why two scales?}
The first task is to put a low-cost Gaussian cloud around a suitable
center. Section~\ref{sec:frame} constructs the affine coordinates so
that the comparator is within distance $D$ and a low sublevel set has
small Gaussian width. Rescaling distances by $R$ puts the comparator
within radius $K$. At this radius we can afford order $K$ accelerated
steps, but not a gradient estimate accurate to $1/K$ in every direction.
Instead, the sampler of Section~\ref{sec:sampler} controls inner products
with points of the low sublevel set and with one specified line.
Section~\ref{sec:filter} uses cheaper, coarser smoothing to turn this
directional control into the two inequalities needed by acceleration.
One last chain returns an average. For orientation, the three contributions
to the expected cost, up to powers of $L$, will be
\[
 \underbrace{d^3/h}_{\text{frame}}\quad+\quad
 \underbrace{K d R^2\kappa^2/G}_{\text{fine chains}}\quad+\quad
 \underbrace{K^2 d R^2/h}_{\text{coarse filters}} .
\]

We specify absolute powers of $L$ for slack. Throughout, $O(\cdot)$ has
absolute constants independent of $C_0$ once it is sufficiently large.
Terms bounded by a fixed polynomial in $L,d/G$ times $e^{-c_0 L}$ for an
absolute $c_0>0$ are negligible compared to any \emph{fixed required} inverse
polynomial here, by increasing $C_0$ once. We use $o(1)$ for quantities
uniformly small as $C_0$ increases. We call errors bounded by $e^{-c_0 L^2}$
up to polynomial factors \emph{tiny}. All iteration counts are polynomial in
$L,d/G$. This convention also covers $d=1$.

\subsection{Removing the boundary from the unknown part}
Let $\delta=10^{-5}G$, $b_0=1-\delta$, $r(x)=\max(1,|x|/b_0)$,
$\pi x=x/r(x)$, $P(x)=2(r(x)-1)/\delta$. We use the extension of
Fokkema, van der Hoeven, Lattimore and Mayo~\cite[Section~3, pp.~6--7]{FHM}, given by
\begin{equation}\label{eq:extension}
e(x)=r(x)f(\pi x)+P(x),\qquad f_0=\min_{b_0 B} f .
\end{equation}
Specifically, their Lemma~4 uses one copy of $(\pi_+-1)/\epsilon$.
The subsequent paragraph ``Extension and the regret'' uses two. With
$K=B$, $\epsilon=\delta$ and $\pi_+=r$, the latter is exactly
\eqref{eq:extension}. See also Lattimore~\cite[Eq.~(10.6)]{LatBook} and
Bakhtiari, Jamieson, Lattimore and Ratliff~\cite[Section~3, Lemma~1]{BJLR}.
He and Zhang~\cite[Eq.~(5)]{HZ} use the same formula and credit the latter
authors. The extension in~\cite[Lemma~2.2]{MS} adds a radial
correction to the unscaled value at the projection onto $B$.

The restriction of $f$ to $b_0 B$ is $1/\delta$-Lipschitz. To see this, continue a
chord distance $\delta$ past either endpoint and compare secant slopes.
Thus~\eqref{eq:extension} is the infimum of $s f(x/s)+2(s-1)/\delta$ over $s\ge r(x)$. Indeed,
for $t>s\ge r(x)$ the first term decreases by at most
$s|x|(1/s-1/t)/\delta\le(t-s)/\delta$ by the Lipschitz bound and
nonnegativity. The joint perspective is convex (use
weights proportional to the scales), as is its feasible epigraph in $(x,s)$,
so $e$ is convex. It is $O(1/G)$-Lipschitz, by comparing at a common larger
scale then varying that scale. We have $0\le f_0-f_*\le\delta$ by shrinking,
$e\ge f_0+P$, $e\ge f\circ\pi$, and $\min e=f_0$. An unknown part of a
read at $x$ is $r(x)Z$, where $Z$ is the internal read at $\pi x$. The large
penalty is \emph{known} and need never multiply the observation noise.

\paragraph{Concentration conventions.}
In the stochastic proof $W$ denotes a standard Gaussian vector of the
required dimension. All algorithmic draws are fresh unless specified
otherwise. We record two elementary estimates used repeatedly. If centered conditional
increments have conditional $k$th absolute moments at most $k!b^k$ for
$k\ge2$, then their sum over $n$ steps has two-sided tail at most $2e^{-u}$
at $C b(\sqrt{nu}+u)$. Expand the exponential for $|s|b\le1/2$ to get
conditional mgf at most $\exp(2s^2b^2)$, iterate, and choose
$s=\min(1,\sqrt{u/n})/(2b)$ and its negative. For centered increments bounded by
$b_i$ in absolute value the conditional mgf is at most $e^{s^2b_i^2/2}$
by the chord bound and $\cosh$, giving tail $2\exp(-t^2/(2\sum b_i^2))$.
For a standard Gaussian $W$, one-dimensional tails follow from its mgf,
and $\EE e^{|W|^2/4}=2^{d/2}$. In particular $|W|>2\sqrt d L$ or
$|u\cdot W|>L$ for a fixed unit vector has tiny probability. Polynomial
moments on these exceptional events are tiny by Cauchy--Schwarz.

\section{A Gaussian frame for a low sublevel set}\label{sec:frame}

For a compact set $H$ write $w(H)=\EE \sup_{v\in H}W\cdot v$.
Let $x_\circ$ minimize $f$ on $b_0 B$ and $c'=b_0 c$. We construct a mean
$m$ and invertible matrix $A$, with probability at least $1-e^{-\Omega(L)}$,
such that
\begin{equation}\label{eq:frame}
\begin{gathered}
\|A\|\le2/\sqrt d,\qquad \EE e(m+AW)\le f_0+h,\\
|A^{-1}(v-m)|\le D\quad(v=x_\circ,c'),\\
w(\{u:|u|\le2D,\ e(m+Au)\le f_0+6h\})\le C d L^6 .
\end{gathered}
\end{equation}
Here $\|\cdot\|$ denotes operator norm for matrices. Expected cost is
$\widetilde O(d^3/h)$ and the number of plays is deterministically
$\widetilde O(d^3/h^2)$ or less.

\subsection{Updates}\label{sec:updates}

Rounding $n$ up to an integer, take
\[
n=\lceil d^3 L^{34}/h^2\rceil,\quad \alpha=\sqrt{d/n}\,L^{-6},\quad
\lambda=1/(dL^8),\quad \beta=\alpha\lambda/8,\quad H_0=L^{100}(d/G)^{10}.
\]
In particular $\alpha\asymp h/(dL^{23})$, $\beta\asymp h/(d^2L^{31})$,
$\beta n\asymp d L^3/h$ and $\alpha n h\asymp d^2L^{11}$.
Start with $Q_1=dI$, $\mu_1=0$. At an iteration write $S=Q^{1/2}$,
$A_t=S^{-1}$, $X=\mu+A_tW$. Continue only while both
$dI/2\preceq Q\preceq H_0 I$ and $|\mu|\le4D$ hold. Otherwise stop with
a default output. Compute
$p=\EE P(X)$. If $p>1$ take a \emph{virtual} step with
$\varphi=P/p$, baseline $b=0$, and no play. Freeze $p$ at this cloud when
differentiating, so the normalization applies only at the present
shift. Otherwise use $\varphi=e$,
$b=f_0$ and play $\pi X$. The baseline is only for analysis. Write
\[
F=\EE \varphi(X),\quad g=\EE W\varphi(X),\quad
M=\EE (WW^\top-I)\varphi(X).
\]
These are the value, gradient and Hessian at zero of the unit Gaussian
smoothing of $z\mapsto\varphi(\mu+A_t z)$, by differentiation of the
density. In particular $M\succeq0$. On a virtual step use these exact known
derivatives. Otherwise apply the conditional score identity of
Section~\ref{sec:stages}: use the exact derivatives of the smoothed penalty plus
$W r(X)Z$ and $(WW^\top-I)r(X)Z$ respectively, dropping just the latter
two random contributions if $|W|>2\sqrt d L$. Call the estimates $\hat g,\hat M$.
Set
\begin{equation}\label{eq:update}
Q_+=S(I+\beta\hat M)S,\qquad \mu_+=\mu-\alpha Q_+^{-1}S\hat g .
\end{equation}
Hereafter indices indicate the state before an iteration. The fixed
polynomial stopping bounds ensure polynomial growth of the functions of
$W$. In the real branch $|\mu|\le2$ by Jensen applied to $P$. Thus the
retained random multiplier $r(X)Z$ is $O(L)$. The known penalty part in
either branch is nonnegative of expectation at most 1. Its integrals
against any unit linear or centered quadratic projection of $W$ are
$O(L^2)$ by splitting at $|u\cdot W|=L$ and using the tiny tail. Hence
\[
|\hat g|\le C\sqrt d L^2,\quad \|\hat M\|,\ \|\hat M\|_{\rm F}\le C d L^3,
\qquad \beta\|\hat M\|<1/2 ,
\]
where the Frobenius estimate uses the rank-one random term and the known
operator bound. Biases are tiny. For any predictable unit direction the
centered linear and quadratic estimates have the moment bound of Section~\ref{sec:stages}
with $b=CL^2$, from $\EE \exp((u\cdot W)^2/4)=\sqrt2$.

\subsection{Uniform estimates along the run}\label{sec:uniform}

We detail the concentration steps to allow data-dependent sublevel sets
later. All estimates apply up to and including the last update before
stopping, with the state frozen afterward. With probability $1-e^{-\Omega(L)}$, for every
prefix ending at state $j$,
\begin{equation}\label{eq:matrix}
\begin{split}
Q_i&\preceq 2Q_j\quad(i\le j),\\
\tfrac12 Q_j&\preceq dI+\beta\sum_{t<j} S_tM_tS_t\preceq2Q_j,\\
\beta\sum_{t<j}\operatorname{tr}M_t&\le C d L .
\end{split}
\end{equation}
To prove the first two, fix a unit vector $v$, write $q_t=v^\top Q_tv$,
and gate the centered quadratic increments in~\eqref{eq:update} by $q_t\le a$ for each
dyadic $a$ from $d$ through $4H_0$. More precisely, for
$u_t=S_tv/\sqrt{q_t}$ the noise in the quadratic form is
$\beta q_t u_t^\top(\hat M_t-M_t)u_t$. Multiply this by the predictable
indicator of $q_t\le a$ and center conditionally. The scale in the moment
bound is $C\beta a L^2$. With $u=C d L$ in that bound,
the partial sums of these increments are at most
$C\beta a L^2(\sqrt{ndL}+dL)=o(a)$ in absolute value, including tiny bias.
Use a union bound over prefixes, gates, and a Euclidean net of mesh
$\epsilon=(L d/G)^{-1000}$ on the unit sphere. Such nets on a ball of
radius $b$ have size at most $(1+2b/\epsilon)^d$ by packing disjoint
balls of radius $\epsilon/2$. The sphere uses the same packing argument.
Their log sizes are $O(dL)$. For a net point and prefix choose the smallest
gate covering $\max_{i\le j}q_i$, at most twice that maximum since
$Q_+\preceq1.5Q$. This bounds the absolute difference between $q_j$ and
the corresponding quadratic form of the middle matrix by $o(1)\max_{i\le j}q_i$.
The same estimate holds for every unit vector: changing to a neighbor
adds at most $C\epsilon H_0(1+\beta n d L^3)=o(d)$, and the maximum includes
$d$. The middle matrix increases in the positive-semidefinite order.
Applying the estimate also at a time of the maximum shows
$q_j\ge(1-o(1))\max_{i\le j}q_i$. This proves both comparisons, even
$Q_j\succeq(1-o(1))dI$.

In fact no precision stop occurs. Directional Gaussian integration by parts
once gives $v^\top S_t M_t S_t v\le (C/G)|S_t v|$ for unit $v$: the
derivative in physical direction $v$ is bounded by the Lipschitz constant
and the other factor is $W\cdot S_t v$. This identity for nonsmooth
functions follows by first smoothing by an arbitrarily small Gaussian and
passing to the limit. Thus $H=\max_{i\le j}\|Q_i\|$ satisfies
$H\le2d+C\beta n \sqrt H/G$, which gives $H<H_0$ by~\eqref{eq:scales} and
$\beta n=O(d L^3/h)$. For the trace use
$\log(1+x)\ge x-x^2$ for $|x|\le1/2$ in~\eqref{eq:update}. The log determinant increase
is at most $d\log(H_0/d)=O(dL)$, the sum of squared perturbations is
$O(\beta^2 n d^2 L^6)=O(d)$, and the trace martingale times $\beta$ is
$O(\beta d L^2(\sqrt{nL}+L))=O(d)$ uniformly, by summing the directional
moment bounds over the coordinate basis (triangle inequality for moments).
This proves~\eqref{eq:matrix}.

For any $v$ put $x_t=S_t(\mu_t-v)$, $\Phi_t(v)=|x_t|^2/2$. Uniformly for
$|v|\le3$ and prefixes on which $|x_t|\le10D$ for $t<j$, we have
\begin{equation}\label{eq:depth}
\Phi_j(v)-\Phi_1(v)=\sum_{t<j}\left(-\alpha g_t\cdot x_t+
\tfrac\beta2 x_t^\top M_t x_t\right)+O(d^2 L^4).
\end{equation}
Indeed expansion of~\eqref{eq:update} gives precisely the estimated linear and quadratic
terms plus $\alpha^2\hat g^\top(I+\beta\hat M)^{-1}\hat g/2$ whose sum is
$O(n\alpha^2 d L^4)$. On a mesh as above of the radius-three ball gate at
$11D$ and apply the moment bound with scale
$C(\alpha D+\beta D^2)L^2$ and $u=C dL$. The resulting error is
$O(\alpha D L^2(\sqrt{ndL}+dL))=O(d^2L^4)$. For a target prefix the
neighbor's gate is open. Replacing its $x_t$ by the target changes each by
at most $\sqrt{H_0}\epsilon$, so the total additional error is at most
$C n(\alpha+\beta D)d L^3\sqrt{H_0}\epsilon=o(1)$.

\subsection{Focus inequality and cost}\label{sec:focus}

For $|x|=|S(\mu-v)|\le10D$ we claim
\begin{equation}\label{eq:focus}
g\cdot x\ge F-\varphi(v)-2\operatorname{tr} M+
\tfrac\lambda4 x^\top Mx-\text{tiny}.
\end{equation}
Write $l(w)=\varphi(\mu+A_t w)$ and $y=-x$. At shifts $z=s y$,
$0\le s\le\lambda$, the smoothed Hessian $M(z)$ lies between
$M/2-\text{tiny}\,I$ and $2M+\text{tiny}\,I$. Here is a justification
not requiring pointwise bounds on a nonsmooth Hessian. Smooth $l$ first
by a vanishing Gaussian, preserving convexity and the polynomial Lipschitz
bound. On $|w\cdot y|\le 2L|y|$ the shifted to unshifted Gaussian density
ratio is between $1/2$ and 2 since $|z|\le10/L^2$ (zero shift is trivial).
The integral of any nonnegative directional second derivative on the
complement is tiny for either density: majorize the indicator by a smooth
cutoff zero up to $L$, one after $2L$, with derivative bounded by 2, and
integrate by parts once, using the bounded first derivative and the Gaussian
tail. Pass to the limit by the density formula. Taylor expansion now gives
$\EE l(W+\lambda y)\ge F+\lambda g\cdot y+\lambda^2 y^\top M y/4-\text{tiny}$.
On subtracting $\lambda W$ inside $l$, convexity loses at most
$\lambda\EE W\cdot\nabla l(W+\lambda y)=\lambda\operatorname{tr} M(\lambda y)$.
The resulting expectation is at most $(1-\lambda)F+\lambda\varphi(v)$
by convexity. This proves~\eqref{eq:focus}.

Write $B_t=F_t-b_t\ge0$. If $e(v)\le f_0+u$ then
$\varphi_t(v)-b_t\le u$ on both types of steps, as $P(v)\le u$.
Using~\eqref{eq:matrix}--\eqref{eq:focus}, the curvature coefficient
is $\beta/2-\alpha\lambda/4=-3\beta/2$ and the trace charge is
$O(\alpha dL/\beta)=O(d^2L^9)$. Dropping the negative term gives
\begin{equation}\label{eq:bill}
\Phi_j(v)+\alpha\sum_{t<j} B_t\le \Phi_1(v)+\alpha n u+C d^2 L^9 .
\end{equation}
For $x_\circ,c'$ use $u=0,2G$ respectively. Since
$\alpha n h\asymp d^2 L^{11}$ and $G\le100h$, both right sides are
$o(D^2)$. Induction to the first possible exit proves both depths stay
below $D$ and $|\mu|\le1+\sqrt{2/d}D<4D$, so no stop occurs on the
stated event. For $x_\circ$,~\eqref{eq:bill} gives $\sum_{t\le n} B_t=O(n h/L^2)$.
In particular most iterations are real and have $F_t\le f_0+h/2$.
Expected real cost is bounded by the expectation of the sum of its conditional
costs, at most $\sum(B_t+\delta)$ on this event and at most $n$ off it
(apply the event split to the \emph{predictable costs}, not to the random reads).

\subsection{Controlling the width of a sublevel set}\label{sec:width}

Take any state $j$ and let $H$ be the set in~\eqref{eq:frame} with $m=\mu_j,A=A_j$.
It contains the coordinate of $x_\circ$. We prove the width bound for any
finite subset of $H$, then take increasing finite nets by dominated
convergence. Let $Y(W)$ maximize $W\cdot y$ over the finite subset, breaking
ties deterministically, $s=\EE Y$, $U=\EE YW^\top$. Then
$s\in H$, $\operatorname{tr}U=\EE W\cdot Y$ and $U$ is symmetric
positive semidefinite: $Y$ is almost everywhere the gradient of its convex
support function, so Gaussian integration by parts after smoothing gives
the mean Hessian in the limit. The bounded gradients converge off the finite
tie hyperplanes. By~\eqref{eq:matrix},
\begin{equation}\label{eq:width}
\tfrac12\operatorname{tr}U\le d\operatorname{tr}(A_j^\top A_j U)+
\beta\sum_{t<j}\operatorname{tr}(C_t^\top M_t C_t U),\qquad C_t=S_t A_j .
\end{equation}
The initial term is $O(d)$: subtract the coordinate of $x_\circ$ from $Y$
inside $U$ and use that its physical difference has norm at most 3 by
\eqref{eq:extension}, and $\EE |A_jW|\le2$.

For one summand let $C=C_t$, $a_t=S_t(\mu_j-\mu_t)$ and
$l(w)=\varphi_t(\mu_t+A_tw)$. Couple two standard Gaussians $W,V$ with
$\EE WV^\top=r C/\|C\|$, $0\le r\le1/2$. Define
$b(r)=\EE \nabla l(W)\cdot C Y(V)$. Convexity at $W$ towards
$a_t+C Y(V)$ gives
\[
b(r)\le b_t+6h-F_t+\operatorname{tr}M_t-g_t\cdot a_t=:B',\quad
b(0)=g_t\cdot C s,\qquad
b'(0)=\operatorname{tr}(C^\top M_t C U)/\|C\| .
\]
In particular $b$ is nondecreasing: for smoothed functions differentiation
of the Gaussian density in a cross-covariance entry equals its mixed spatial
derivative (differentiate the Gaussian exponential transform), so integrating
by parts twice gives $b'(r)$ as the expectation of the same trace product
with the two pointwise Hessians in place of $M_t,U$, divided by $\|C\|$.
This is nonnegative. At zero independence gives the displayed derivative.
One can first smooth $l$ and the support function throughout, using the
smoothed $l$ also for the right side with a vanishing uniform error and the
smoothed support gradient in the convex hull. All terms at zero pass by
the density identities. This avoids any derivative assumption on the losses.

Here are details on bounding a derivative by the available \emph{one-sided}
oscillation. In singular vector coordinates the Gaussian pairs are
independent across coordinates with correlations $r\gamma_i$, $0\le\gamma_i\le1$.
For normalized Hermite polynomials the paired expectations are zero for
unequal multiindices and $r^{|\nu|}\gamma^\nu$ for equal ones, by expanding
$\exp(z\cdot W-|z|^2/2)$ and its counterpart and taking expectations.
These polynomials span Gaussian $L^2$: a function orthogonal to polynomials
has zero entire Gaussian exponential transform by differentiation at zero,
hence zero Fourier transform after multiplication by the density. For
completeness, convolving that integrable product with any Gaussian gives
zero by the elementary Fourier integral of the Gaussian and Fubini, and
the convolutions approximate the product in $L^1$. Thus Cauchy--Schwarz on
the coefficients gives a series for $b$ with absolute coefficient sum
at most $\|C\|\operatorname{Lip}(l)\,2D$, polynomial by~\eqref{eq:matrix}. Truncation
at $N=\lceil L\rceil$ costs an error $e_N\le C_{\rm abs} 2^{-N}\|C_t\|\operatorname{Lip}(l)D$
on $[0,1/2]$ and preserves the derivative at zero. This error is negligible
even after summing, by the choice of $C_0$. A polynomial of degree $N$ on this interval has endpoint
derivative bounded by $C N^2$ times its sup norm: interpolate on the affine
images of $\cos(j\pi/N)$, $0\le j\le N$. At endpoint 1 on $[-1,1]$ the
nonendpoint basis derivatives have magnitude at most
$2/(1-\cos(j\pi/N))$ by the nodal polynomial
$(x^2-1)(\sin(N\arccos x)/\sin(\arccos x))$ and differentiation. The
endpoint basis derivative is minus their sum. Sum using
$1-\cos(j\pi/N)\ge2j^2/N^2$ and rescale. Apply this to the truncation
minus $b(0)$. Monotonicity gives
\begin{equation}\label{eq:widthderiv}
\operatorname{tr}(C^\top M_t C U)\le C_{\rm abs} L^2
\left(6h-B_t+\operatorname{tr}M_t+g_t\cdot S_t(\mu_t-v)+e_N\right),
\qquad v=\mu_j+A_j s .
\end{equation}
The physical point $v$ has $|v|\le2$ and $e(v)\le f_0+6h$.
All its earlier depths are at most $D+\sqrt2(2D+D)<10D$ by comparison to
$x_\circ$ and~\eqref{eq:matrix}. Put $X=\alpha\sum_{t<j}g_t\cdot S_t(\mu_t-v)$ and
$Y=\beta\sum_{t<j}x_t^\top M_t x_t$. By~\eqref{eq:depth} and $\Phi_j\ge0$,
$X\le Y/2+O(d^2 L^4)$. Equation~\eqref{eq:focus} gives $X\ge2Y-O(d^2L^{11})$ by~\eqref{eq:matrix}.
Hence $X=O(d^2 L^{11})$ in absolute value. Insert~\eqref{eq:widthderiv} in~\eqref{eq:width}: the sum is at most
$C L^2(\beta n h+dL+\lambda d^2 L^{11}+1)=O(dL^5)$, proving~\eqref{eq:frame}.

\subsection{Selecting a cloud}\label{sec:select}

Draw $\lceil L^2\rceil$ indices independently uniformly from the recorded
run. Discard virtual indices. At a real index estimate $F_t$ by adding the
known penalty mean to the average of $\lceil L^6/h^2\rceil$ fresh unknown
reads clipped by dropping the contribution for $|W|>2\sqrt d L$. Keep
the smallest estimate. If the run stopped or no real index was drawn, report
failure. By~\eqref{eq:bill}, the probability of missing every good index is tiny on
the run event. Bounded concentration and tiny bias give simultaneous errors
at most $h/8$ except with tiny probability. Thus~\eqref{eq:frame} holds. Although some
tested clouds may be expensive, averaging over their uniform indices gives
expected cost $O(h)$ per scheduled validation read by~\eqref{eq:bill}, including the
exceptional run probability. This proves the claimed price of the frame.

\section{Fine smoothing and a bounded-read sampler}\label{sec:sampler}

Condition on a good frame, meaning that~\eqref{eq:frame} holds. The
coordinates in this section are in units of
$R$. Define for $0<\sigma\le1$
\[
F_\sigma(z)=\EE e(m+A(Rz+\sigma W)),\quad
P_\sigma(z)=\EE P(m+A(Rz+\sigma W)),\quad U_\sigma=F_\sigma-P_\sigma.
\]
The learner can compute the penalty integral directly. In particular
$F_\sigma(0)\le F_1(0)\le f_0+h$ and $P_\sigma(0)\le P_1(0)\le h$.
To see this, add independent Gaussian noise of variance $1-\sigma^2$ in the frame
and use conditional Jensen, then~\eqref{eq:frame}. We have
$0\le U_\sigma\le1+\delta P_\sigma/2$. In $P_\sigma\le8$ the physical
center has norm at most 2. First and second derivatives of $P_\sigma$ and
$F_\sigma$ there are bounded in norm by $C L^2(R/\sigma)^j$, $j=1,2$,
by the directional Gaussian density identities of Section~\ref{sec:frame} with the scale
factor, nonnegativity, bounded expectations and tiny tail. All derivatives
of the \emph{known} part can be calculated without plays.

\subsection{A convex cutoff with an implementable gradient}\label{sec:cutoff}

Take $\sigma=1/\kappa$, abbreviate $F=F_\sigma$, $p=P_\sigma$, $a=R\kappa$.
We construct a globally convex $C^{1,1}$ function $H$ such that

\begin{itemize}
\item $H=F$ when $p\le1$, $H\ge F$ when $p\le8$, and $H\ge1$ elsewhere;
\item $H(z)\ge f(\pi(m+ARz))$ and $H\ge f_0$;
\item $|\nabla H|\le C a L^3$ and $\operatorname{Lip}(\nabla H)\le C a^2 L^{20}$.
\end{itemize}

This precaution matters for steep boundary losses. Take the supremum of
zero and the supporting planes of $p$ at $p\le8$, denoting it by $p_c$.
It is convex, $C a L^2$-Lipschitz and equals $p$ in that region. Outside,
$p_c\ge8$ by the tangent where the segment from zero crosses level 8
($p(0)\le h$ by convexity and~\eqref{eq:frame}). Put
\[
Q(z)=\min_x\{p_c(x)+|z-x|^2/(2\ell)\},\qquad
\ell=(a^2 L^8)^{-1},\qquad B_c=2Q-4 .
\]
This known convex function $Q$ is between $p_c-.01$ and $p_c$ by minimizing
the Lipschitz lower bound. If $x_z$ is the unique minimizer, comparison
at the same $x_z$ gives gradient $(z-x_z)/\ell$ (the supporting lower
bound follows from the optimality subgradient at $x_z$). Monotonicity of
these subgradients gives $|(z-x_z)-(v-x_v)|\le|z-v|$, so the gradient has
Lipschitz constant $1/\ell$ and norm at most $\operatorname{Lip}(p_c)$.

Let $M_0=100L$, $m_0$ the next odd integer at least $L^6$, and $b(s)$ the
probability of a strict majority of successes in $m_0$ independent trials
of probability $1/2+s/(2M_0)$, $|s|\le M_0$. This is nondecreasing,
$b(-s)=1-b(s)$, and $b(-1)$ is tiny by the bounded tail bound. Set
\[
w_0(s)=\left[\frac{b(s)-b(-1)}{1-2b(-1)}\right]_{[0,1]},\quad
\rho(s)=\int_{-1}^s w_0(t)\,dt,
\]
extending $w_0$ by 0 to the left and 1 to the right. It differs from
$b$ by a tiny amount on its domain and has Lipschitz constant $O(L^6)$
by coupling the trials with common uniforms. Thus $\rho$ is convex, zero
below $-1$, equal to $s$ above 1 by symmetry, and at least $\max(0,s)$.
Define
\begin{equation}\label{eq:cutoff}
H=\begin{cases} B_c+\rho(F-B_c),&p\le8,\\ B_c,&p>8.\end{cases}
\end{equation}
Inside, the two-input function is convex and nondecreasing in each input.
For $p\le1$, $F-B_c\ge1$. Near $p=8$, $F-B_c<-1$ by the bound on
$U_\sigma$, so the two formulas agree in a neighborhood. Convexity and the
gradient bounds follow by restricting to lines, using the derivative bounds
and $0\le w_0\le1$. Outside, $B_c\ge11$. Jensen and~\eqref{eq:extension} yield the remaining
claims. In particular we need no oracle outside $p\le8$.

Write $H_1=(H-f_0)/G$, $B_g=a L^{50}/G$. At each $z$ we can generate
an estimate $D_z$ of $\nabla H_1(z)$ using at most $m_0+1$ plays, with
\begin{equation}\label{eq:read}
|\EE D_z-\nabla H_1(z)|\le\text{tiny},\quad
\EE |D_z|^2\le C d B_g^2,\quad
\EE [\text{cost}]\le(m_0+1)(G H_1(z)+\delta).
\end{equation}
There is a conditional coupling, used only for analysis, with a standard
normal $Z_0$ such that
\begin{equation}\label{eq:coupling}
|D_z-\nabla H_1(z)-B_g Z_0|\le C B_g \quad\text{almost surely}.
\end{equation}
This is a norm bound independent of $\sqrt d$. To construct it, if $p>8$
return the known gradient divided by $G$ plus $B_g$ times a fresh standard
Gaussian. Otherwise a scalar read $Y$ uses $X=m+A(Rz+W/\kappa)$ and
$Y=r(X)Z\mathbf{1}_{|W|\le2\sqrt d L}$ with the internal read at $\pi X$.
Then $0\le Y\le 10 L$ for large $L$. Conditioning first on $\mathcal G_t$
at this play, hence on $W$, gives $\EE Y=U_\sigma(z)$ and
$a\EE WY=\nabla U_\sigma(z)$ up to tiny truncation errors.
Use $m_0$ such independent reads to make a majority bit $I$ with per-trial
probability $1/2+(p+Y-B_c)/(2M_0)$, a legal probability. Its mean is
$w_0(F-B_c)$ up to tiny error by independence and the coupling bound for
$b$. With one \emph{fresh} read $(W,Y)$ independent of the majority
trials, choose a sign $J_0$ with conditional
mean $I aY/(G B_g)$, in $[0,1/2]$. Return
\[
D_z=\frac{I\nabla p+(1-I)\nabla B_c}{G}+B_g J_0 W .
\]
This proves~\eqref{eq:read} by the chain rule, since each play costs in expectation
at most $F-f_0+\delta$. The density of $J_0W$ relative to standard Gaussian
lies between $1/2$ and $3/2$: at $w$ the ratio is one plus half the
difference of the two conditional sign means at $w$ and $-w$.

Any density ratio $q$ between these constants admits a coupling to standard
Gaussian with bounded Euclidean displacement. We use the Ornstein--Uhlenbeck
flow as in the reverse heat-flow construction of Kim and Milman~\cite{KM} to
control displacement. Let
$q_t(x)=\EE q(e^{-t}x+\sqrt{1-e^{-2t}}W)$, $t>0$. Differentiation of
the kernel gives $\partial_t q_t=\Delta q_t-x\cdot\nabla q_t$ and
$|\nabla q_t|\le C e^{-t}/\sqrt{1-e^{-2t}}$ by a \emph{unit} directional
Gaussian integral. With $\phi$ the Gaussian density, $q_t\phi$ thus solves
the continuity equation with velocity $-\nabla\log q_t$. Since $q_t\ge1/2$
and $\int_0^\infty e^{-t}/\sqrt{1-e^{-2t}}\,dt=\pi/2$, the integrated
supremum speed is dimension-free. On any compact positive time interval
the velocity is globally Lipschitz (differentiate twice). The ODE transports
these densities because along each trajectory the density times the flow Jacobian
is constant by the equation. Start at time 1 with density $q_1\phi$ and
flow both ways. Paths have limits at both ends with displacement bounded
by the integrated speed. The endpoint laws are $q\phi$ and $\phi$, since
the law at $t$ is that of $e^{-t}X+\sqrt{1-e^{-2t}}W$ for independent
$X\sim q\phi$ by Gaussian symmetry. To obtain~\eqref{eq:coupling}, condition
first on the majority bit $I$, couple the corresponding signed normal to
a standard normal, then add the known vector term. That term and
$\nabla H_1$ both have norm $O(B_g)$. The integral and ODE construction
is measurable in $z$ and is used only for analysis.

\subsection{A smooth potential}\label{sec:potential}

Let $\theta=1/(d L^{100})$. Define
\[
J(y)=-\theta\log\EE \exp(-H_1(y+\sqrt\theta W)/\theta),\quad
V_y(x)=H_1(x)+\tfrac12|x-y|^2,
\qquad \Pi_y(dx)\propto e^{-V_y(x)/\theta}\,dx.
\]
Let $\bar x_y$ be its mean. Gaussian differentiation and Jensen give
\begin{equation}\label{eq:free}
\nabla J(y)=y-\bar x_y,\quad
J(y+u)\le J(y)+\nabla J(y)\cdot u+|u|^2/2,\quad
0\le H_1(\bar x_y)\le J(y)\le H_1(y)+o(1).
\end{equation}
For the upper quadratic inequality, changing the reference Gaussian
mean gives
\[
 J(y+u)-J(y)=\tfrac12|u|^2-\theta\log\EE_{X\sim\Pi_y}
 \exp\!\left(\frac{u\cdot(X-y)}{\theta}\right).
\]
Apply Jensen to the logarithm. Write $N_z$ for the Gaussian with mean
$z$ and covariance $\theta I$. For $v=\bar x_y$ we have the stronger
lower bound
\begin{equation}\label{eq:entropy}
\begin{aligned}
 J(y)&=\EE_{\Pi_y}H_1+\theta\KL{\Pi_y}{N_y}\\
     &=\EE_{\Pi_y}H_1+\theta\KL{\Pi_y}{N_v}+\tfrac12|v-y|^2
      \ge V_y(v).
\end{aligned}
\end{equation}
The equalities follow by expanding the log densities and using
$\EE_{\Pi_y} X=v$ for the coordinate variable $X$. The inequality uses
convexity of $H_1$ and $u\log u\ge u-1$. For the last bound in~\eqref{eq:free} replace
the reference Gaussian by one with standard deviation multiplied by
$e^{-L}$: its density times $e^{-dL}$ is no bigger than the original.
Jensen then costs at most $\theta d L+\operatorname{Lip}(H_1)e^{-L}\sqrt{d\theta}=o(1)$.
Also $|\nabla J(y)|^2\le2J(y)$ by the quadratic inequality. We prove
convexity of $J$ as part of the sampling argument, without assuming a
marginal log-concavity theorem.

\subsection{Discretization and concentration}\label{sec:discretize}

Use $\tau=2\theta/B_g^2$, $n_s=\lceil L^2/\tau\rceil$. At frozen $y$ start
$X_0=y$ and iterate
\begin{equation}\label{eq:iterate}
X_{i+1}=X_i-\tau(X_i-y+D_{X_i}).
\end{equation}
The force estimate is $a_y=X_{n_s}-y$, estimating $g_y=-\nabla J(y)$.
The number of plays is $\widetilde O(d R^2\kappa^2/G^2)$. We prove that
if $J(y)$ is bounded by a fixed polynomial in $L,d/G$, then for a fixed
compact $S_0\ni0$ of radius at most $K$ and $w(S_0)\le C\sqrt d L^6$,
and a fixed subspace $U$ of dimension at most one, with conditional
probability $1-e^{-\Omega(L)}$ the error $\epsilon=a_y-g_y$ satisfies
\begin{equation}\label{eq:force}
|\epsilon|\le1,\qquad K|\epsilon_U|\le\varepsilon,
\qquad \sup_{v\in S_0}|\epsilon\cdot v|\le\varepsilon,
\qquad \varepsilon=10^{-13}.
\end{equation}
Subscripts on vectors denote orthogonal projection. The center, set and
line may be fixed by all preceding data. The following proof gives slack
to replace $\varepsilon$ by any fixed positive constant.

\paragraph{Pure Gaussian iteration.} Write $V=V_y$ and
$M=1+C a^2 L^{20}/G$ for a gradient Lipschitz bound. For
$0<t\le\tau$ the map $T_t(x)=x-t\nabla V(x)$ is $(1-t)$-Lipschitz since
$I\preceq\nabla^2 V\preceq MI$ and $tM\le1/4$. Here and in the following
Hessian comparisons one can smooth first and pass to the limit for
$C^{1,1}$ functions. The iteration $T_t(x)+\sqrt{2t\theta}Z$ with fresh
standard normals has a unique stationary law with finite second moments:
start at a fixed point at time $-j$ with a common sequence of innovations
and pass to time zero. Consecutive approximations have $L^2$ differences
bounded by a geometric sequence by contraction. Synchronous coupling proves
uniqueness among finite-second-moment laws. Denote the law by $\pi_t$.
Let $x^\dagger$ minimize $V$. By contraction toward $x^\dagger$, at
stationarity $\EE|X-x^\dagger|^2\le2t\theta d/(1-(1-t)^2)\le2\theta d$.
Expansion before taking expectations gives
\[
 2\EE[\nabla V(X)\cdot(X-x^\dagger)]
 = t\EE|\nabla V(X)|^2+2\theta d.
\]
Integrating the Hessian on the segment from $x^\dagger$ to $x$ gives
$\nabla V(x)\cdot(x-x^\dagger)\ge|\nabla V(x)|^2/M$.
Since $tM\le1/4$, this implies $\EE|\nabla V(X)|^2\le2M\theta d$.

We need a dimension-sensitive mean estimate:
\begin{equation}\label{eq:bias}
|\EE_{\pi_t}X-\bar x_y|\le C\sqrt{t M\theta d}.
\end{equation}
Couple one full step from $x$ to two half steps from $z$ by adding the
same two Gaussian increments. Let $z'$ be the intermediate point. In
stationarity $\EE |z'-z|^2\le C t\theta d$ by the gradient bound.
The new difference is $x-z-t(b_1+b_2)/2$ with
$b_1=\nabla V(x)-\nabla V(z)$, $b_2=\nabla V(x)-\nabla V(z')$.
For each difference $b$ with argument difference $v$,
$b\cdot v\ge |v|^2/2+|b|^2/(2M)$ by integrating the Hessian.
For $b_2$ use also $b_2\cdot(z'-z)\ge-|b_2|^2/(4M)-M|z'-z|^2$.
Expansion therefore bounds the new squared distance by
$(1-t/2)|x-z|^2+t M|z'-z|^2$. Apply this in the joint stationary
coupling (the paired map also contracts). The mean difference is at most
$C\sqrt{t M\theta d}$. Sum over dyadic halvings.

To identify the limit, fix all parameters except $t\downarrow0$. At
$X\sim\Pi_y$ propose $Y=T_t(X)+\sqrt{2t\theta}Z$. The log ratio of
reverse to forward joint densities is
\[
\frac{V(X)-V(Y)+\frac12(Y-X)\cdot(\nabla V(X)+\nabla V(Y))}{\theta}
+\frac{t}{4\theta}(|\nabla V(X)|^2-|\nabla V(Y)|^2).
\]
The first numerator is $O(M|Y-X|^2)$ by gradient Lipschitzness. The
second difference of squares is bounded by
$M|Y-X|(|\nabla V(X)|+|\nabla V(Y)|)$. The symmetric minimum of the two
joint densities contributes zero to the change of any 1-Lipschitz test.
The rest contributes at most the expectation under the forward law of
the absolute log ratio times $|Y-X|$, since $1-e^{-s}\le s$ for $s\ge0$.
This is $O_{d,G,y}(t^{3/2})$ by Gaussian moments and the quadratic tails
of $\Pi_y$. Iterating on the test function contracts its Lipschitz constant
by $1-t$ each time. Summing shows convergence of the stationary means to
$\bar x_y$. This proves~\eqref{eq:bias} uniformly in the parameters.
With two different centers the synchronous pure maps differ by at most
$(1-t)|x-z|+t|y-y'|$. Thus their stationary means differ by at most
$|y-y'|$, also in the limit. Consequently $\nabla J(y)=y-\bar x_y$ is
monotone, proving convexity by integration on lines.

\paragraph{Fluctuations.} The pure chain at $t=\tau$ started from $y$ differs in
mean from stationarity by at most
$e^{-L^2}(\sqrt{2\theta d}+|y-\operatorname*{arg\,min} V|)$, tiny since the last distance
is at most $\operatorname{Lip}(H_1)$. Its terminal value is a function
of all the independent normal innovations with Lipschitz constant at most
$\sqrt{2\tau\theta\sum_{j\ge0}(1-\tau)^{2j}}\le\sqrt{2\theta}$.
For a $b$-Lipschitz map $T$ of Gaussian input $Z$ and any finite nonnegative
convex test $\Phi$ used below,
\begin{equation}\label{eq:comparison}
\EE \Phi(T(Z)-\EE T(Z))\le
\EE \Phi((\pi/2)b W).
\end{equation}
Here $\pi/2$ is the angle, not the action map. To verify~\eqref{eq:comparison}, first
smooth $T$, use Jensen with an independent copy $Z'$, and integrate the
derivative along $Z'\cos s+Z\sin s$, $0\le s\le\pi/2$. At each angle the
velocity is independent standard normal. Conditional on position the
image under the derivative has covariance at most $b^2 I$. Adding an
independent centered Gaussian of the remaining covariance increases a
convex expectation by Jensen. Jensen in the angle gives~\eqref{eq:comparison}. Smoothing
can be removed by uniform convergence and Gaussian tails for our tests.
The scalar case with $\Phi=\exp$ and its rescalings gives a centered
mgf bound $\exp(C b^2 s^2)$ at $s$. Apply~\eqref{eq:comparison} to the exponential of
$s\sup_{v\in S_0}|v\cdot x|$, $s\ge0$. This support functional itself is
$K$-Lipschitz and has Gaussian expectation at most $2w(S_0)$ since $0\in S_0$.
The scalar mgf bound and exponential Markov give a bound
$C\sqrt\theta(w(S_0)+K L)$ on the pure centered fluctuation tested on
$S_0$, except with tiny probability. Taking the unit ball or the unit
segment in $U$ gives $C\sqrt\theta(\sqrt d+L)$ in norm and
$C\sqrt\theta(1+L)$ on the line.

\paragraph{Read error.} Couple~\eqref{eq:iterate} to the pure chain with $t=\tau$ by~\eqref{eq:coupling},
using the negative of $Z_0$ as innovation. The distance vector evolves
as $d_{i+1}=v_i+\tau e_i$ with $|v_i|\le(1-\tau)|d_i|$ predictable,
$|e_i|\le C B_g$ and mean tiny conditional on the past, not on the
current common innovation. With probability at least
$1-e^{-\Omega(L^2)}$ it stays within $r_*=L^2\sqrt\theta$ for the whole run.
Indeed square the recursion up to first exit, using coefficient $1-\tau$
on the old square. For any proposed exit time the geometrically weighted
sum of deterministic errors is at most $C\tau B_g^2+\text{tiny}=O(\theta)$.
The centered cross terms, stopped at exit, have bounds
$C\tau B_g r_*(1-\tau)^j$ at lag $j$, with sum of squares
$O(\theta r_*^2)$. The bounded martingale estimate of Section~\ref{sec:stages} makes
an excess of $r_*^2/2$ have probability $2e^{-\Omega(L^4)}$. Take a union bound
over the polynomial number of steps. Since $\tau M\le C\theta$,
$K\le2\sqrt d L^6$, and $\sqrt\theta=1/(\sqrt d L^{50})$, combining this
with~\eqref{eq:bias} and the fluctuations proves~\eqref{eq:force}.

\subsection{Cost and final point}\label{sec:samplerprice}

In expectation, the average $H_1(X_i)$ over $0\le i<n_s$ is at most
$(1+o(1))J(y)+o(1)$. Indeed take $v=\bar x_y$. Expansion of~\eqref{eq:iterate} and
convexity give, conditionally at $x=X_i$,
\[
\EE_i|X_{i+1}-v|^2\le |x-v|^2-2\tau(V_y(x)-V_y(v))
-\tau|x-v|^2+2\tau\,\text{tiny}\,|x-v|
+C\tau^2(d B_g^2+|x-y|^2).
\]
Use $|x-y|^2\le2|x-v|^2+2|v-y|^2$ and absorb the bias and the first
square into the negative term. Sum, divide by $2\tau n_s$ and use
$X_0=y$ to obtain
\[
 \frac{1}{n_s}\sum_{i<n_s}\EE H_1(X_i)
 \le V_y(v)+\frac{|y-v|^2}{2\tau n_s}
 +C\tau(d B_g^2+|y-v|^2)+\text{tiny}.
\]
Now $|y-v|^2/2\le V_y(v)\le J(y)$ by~\eqref{eq:entropy},
$\tau d B_g^2=2d\theta=o(1)$ and $n_s\tau\ge L^2$, as required.

By~\eqref{eq:read} the expected cost of this sampler is
$\widetilde O(dR^2\kappa^2/G)\,(1+J(y))$. For the final point use the
same chain but return $\pi(m+AR\bar X)$ for $\bar X=n_s^{-1}\sum_{i<n_s}X_i$.
By Jensen and~\eqref{eq:cutoff} its expected cost divided by $G$ is at most
$(1+o(1))J(y)+o(1)+10^{-5}$.

\section{Filtering the force using cheaper reads}\label{sec:filter}

\subsection{The comparison set}\label{sec:set}

Define the target and starting points in scaled frame coordinates by
\[
u=(1-1/\kappa)A^{-1}(x_\circ-m)/R,\qquad
\xi_0=(1-1/\kappa)A^{-1}(c'-m)/R .
\]
Both have norm at most $K$. Their fine clouds are convex combinations of
the physical points $x_\circ,c'$ and the frame cloud, with weight $1/\kappa$
on the latter. Hence $F_{1/\kappa}(u)\le f_0+h/\kappa$ and
$F_{1/\kappa}(\xi_0)\le f_0+G+\delta+h/\kappa$. In both cases the mean
penalty is at most $h/\kappa$, by convexity of $P$. Thus~\eqref{eq:cutoff}, \eqref{eq:free} give
\begin{equation}\label{eq:start}
J(u)\le .001,\qquad J(\xi_0)\le1.01 .
\end{equation}
Take a reference estimate $f_r$ of $F_{1/2}(0)$ within $h/4$ using
$\lceil L^6/h^2\rceil$ reads with the same truncation as in Section~\ref{sec:select},
adding the known penalty mean. This succeeds except with tiny probability,
and the expected cost is $\widetilde O(1/h)$ by~\eqref{eq:frame}. Use the known domain
and the unknown convex function
\[
\begin{gathered}
E=\{w: |w|\le K,\ P_{1/2}(w)\le1\},\qquad
\psi(w)=(F_{1/2}(w)-f_r)/h,\\
l=2,\qquad S_0=\{w\in E:\psi(w)\le l+1\}.
\end{gathered}
\]
$E$ is compact convex and contains zero. We have $|\psi(0)|\le1/4$,
$-h/4\le f_r-f_0\le5h/4$. The cloud at $u/2$ of scale $1/2$ is the
midpoint of the physical center at $u$ and the frame cloud, so $u/2\in E$
and $\psi(u/2)\le 1/4+(1+1/\kappa)/2\le l$. For $w\in S_0$,
$e(m+ARw)\le F_{1/2}(w)\le f_0+6h$. Since $RK\le2D$,~\eqref{eq:frame} gives
$w(S_0)\le C\sqrt d L^6$. These facts hold on the good frame and reference
event. The learner only needs $E$ to run the filter.

\subsection{Deterministic filter}\label{sec:exactfilter}

The input is $a\in\RR^d$, $|a|\le M_a=1000$, and a subspace $U$ of
dimension at most one. Write subscripts $U,\perp$ for the projections. Fix
\[
b=10^{-6},\qquad \omega=10^{-22},\quad \rho_U=10^{-22}/K^2,
\qquad r_0=1/K,\quad \sigma_q=K^{-3} .
\]
Use the convex penalty $\mathcal P(q)=q^2/2+q^{m_p}$ on $[0,2]$, with
integer $m_p\ge2$ specified below, and
$\chi(s)=\max_{0\le q\le2}\{q(s-l)-\mathcal P(q)\}$.
Then $\chi$ is convex nondecreasing, is zero for $s\le l$, and
$\chi(s)\ge s-l-3/2$. Minimize over $r\ge r_0$, $p\in rE$ the function
\begin{equation}\label{eq:prox}
\tfrac12|p_\perp-a_\perp|^2+\tfrac{\rho_U}2|p_U|^2+\tfrac\omega2 r^2
+r(b+\chi(\psi(p/r))).
\end{equation}
The last part is the perspective of a convex function, so the problem is
strongly convex in a weighted metric, coercive, and has a unique solution
$(p,r)$. Define $v=p_\perp+a_U$. Comparison with $(0,r_0)$ gives
\begin{equation}\label{eq:normfilter}
|p_\perp-a_\perp|^2+\rho_U|p_U|^2+\omega r^2\le (M_a+2)^2,
\quad |v|<4000 .
\end{equation}
Moving from $(p,r)$ by adding $t(w,1)$ for $w\in E$, $\psi(w)\le l$,
increases the perspective term by at most $tb$, by convexity with weights
$r,t$. The first-order condition gives
\begin{equation}\label{eq:lead}
(a-v)\cdot w\le b+\omega r+\rho_U |p_U|K\le2\cdot10^{-6}.
\end{equation}
Next, if $r>r_0$ vary both $p,r$ by the same multiplicative factor to get
\[
(a-v)\cdot v=\rho_U|p_U|^2+\omega r^2+r(b+\chi(\psi(p/r))).
\]
At $r=r_0$ vary $p$ alone toward zero, where $\chi(\psi(0))=0$. This gives
$(a-v)\cdot v\ge\rho_U|p_U|^2+r\chi(\psi(p/r))$.
Suppose $a=g+\epsilon$ satisfying~\eqref{eq:force}. Then
$\sup_{w\in S_0}|\epsilon_\perp\cdot w|\le2\varepsilon$.
Every $w\in E$ belongs to $\max(1,\psi(w)-l)S_0$ by contracting towards
zero. The multiplier is at most $5/2+\chi(\psi(w))$. In particular,
\[
 |\epsilon\cdot v|\le r|\epsilon_\perp\cdot(p/r)|+|\epsilon_U||a_U|
 \le 5r\varepsilon+2r\varepsilon\chi(\psi(p/r))+M_a\varepsilon/K.
\]
The $r\chi$ term absorbs the middle error. The $r b$ term absorbs
$5r\varepsilon$ when $r>r_0$, and at the floor this costs only
$5\varepsilon/K$. Substituting $g=a-\epsilon$ gives in both cases
\begin{equation}\label{eq:alignment}
g\cdot v\ge |v|^2-(5+M_a)\varepsilon/K .
\end{equation}
\subsection{Computing the filter from plays}\label{sec:solve}

We prove that an estimate $\hat v$ can, conditionally on the input, satisfy
\begin{equation}\label{eq:estimate}
|\hat v|\le5000,\qquad |\EE \hat v-v|\le\varepsilon/K,
\qquad \EE |\hat v-v|^2\le\varepsilon/K
\end{equation}
at expected cost $\widetilde O(K d R^2/h)$. This is where the difference
between bias and second moment saves a factor $K$.

For $w\in E$, one read at $X=m+A(Rw+W/2)$ gives estimators $\tilde\psi,\tilde m$
for $\psi(w),\nabla\psi(w)$: add respectively the known terms
$(P_{1/2}(w)-f_r)/h$, $\nabla P_{1/2}(w)/h$ to the unknown terms
$r(X)Z/h$, $2R W r(X)Z/h$. Drop both unknown terms when $|W|>2\sqrt d L$
or the absolute projection on either the line $U$ or the direction of $w$
exceeds $L$, ignoring zero directions. Biases are tiny. Uniformly
\begin{equation}\label{eq:readbounds}
|\tilde\psi-l|\le H_c=L^4/h,\quad |\tilde m|\le C R\sqrt d L^3/h,
\quad |\tilde m_U|,\ |\tilde m\cdot w|/|w|\le C R L^3/h,
\end{equation}
with the zero quotient interpreted as zero. The known penalty derivatives
are controlled by Section~\ref{sec:sampler} because $P_{1/2}\le1$. Set
$m_p=1+\lceil\log_2 H_c\rceil$. Then $\mathcal P'(2)\ge H_c$ and
$\sup_{[0,2]}\mathcal P''\le1+m_p^2 H_c$.

Replace $\chi$ in~\eqref{eq:prox} by its maximand to obtain a convex-concave function
$\mathcal L(p,r,q)$. Use the saddle operator (gradient in the minimizing
variables, negative gradient in the maximizing variable) with the estimate
at $w=p/r$ given by
\begin{equation}\label{eq:operator}
\widehat{\mathcal F}=\begin{pmatrix}
p_\perp-a_\perp+q\tilde m_\perp\\
\rho_U p_U+q\tilde m_U\\
\omega r+b+q(\tilde\psi-l-\tilde m\cdot w)-\mathcal P(q)\\
-r(\tilde\psi-l-\mathcal P'(q))
\end{pmatrix}.
\end{equation}
The true operator $\mathcal F$ replaces the tilded terms by their targets.
On triples use the squared norm
$\|x\|_s^2=|p_\perp|^2+\rho_U|p_U|^2+r^2+\sigma_q q^2$ with matrix $M_s$.
Its dual uses the reciprocal weights. The solution $x^*$ of~\eqref{eq:prox} augmented
by its unique maximizing $q$ is a saddle point. Indeed that maximizer is
continuous by compactness and uniqueness. Comparing maximands before and
after a directional displacement shows that the derivative of their maximum
is the partial derivative there, so the minimizing variational inequality
holds at that fixed $q$. The maximizing one holds by definition. For any
feasible $x$,
\begin{equation}\label{eq:strong}
\mathcal F(x)\cdot(x-x^*)\ge\omega\|x-x^*\|_s^2 .
\end{equation}
Integrating the derivative of the operator along the segment shows why.
Mixed blocks cancel, the primal block dominates the quadratic of~\eqref{eq:prox},
and the dual block is $r\mathcal P''(q)\ge r_0\ge\omega\sigma_q$.
This calculation on the cone uses convexity on its segments and $r>0$.
Add the variational inequality at $x^*$.

\paragraph{One accuracy.} Start at $x_0=(0,r_0,0)$. Choose the fixed constant
$B_*=10^{18}$, so~\eqref{eq:normfilter} and $q\in[0,2]$ imply $\|x^*-x_0\|_s<B_*/4$.
Stop if $\|x_i-x_0\|_s>B_*$, including a check at termination. While
running, $r\le B_*+1$, and a deterministic bound is
\[
\|\widehat{\mathcal F}\|_{s,*}^2\le V_s=d R^2 L^{100}/h^2.
\]
Indeed the terms from~\eqref{eq:readbounds}, \eqref{eq:operator} are bounded by
$C L^{12}(dR^2+K^2R^2+K^3+1)/h^2$ in squared dual norm, since
$m_p=O(L)$, $2^{m_p}\le4H_c$, and $|w|\le K$. This is covered by $V_s$
using~\eqref{eq:scales}. The operator bias in dual norm is tiny. At level $j\ge0$ use
\[
\eta_j=2^{-j}/(L^4 V_s),\qquad n_j=\lceil L^2/(\omega\eta_j)\rceil .
\]
Take $n_j$ steps of metric projection of $x_i-\eta_j M_s^{-1}\widehat{\mathcal F}_i$
onto the cone constraints in~\eqref{eq:prox} times $[0,2]$. Return $p_{n_j,\perp}+a_U$
on success and $a_U$ on early stop. All levels used below have
$j=O(\log(2K L))$. Two facts about a step ($\eta=\eta_j$) are
\begin{equation}\label{eq:radial}
r_{i+1}\ge\max(r_0,r_i-\eta\hat F_{r,i}),\qquad
q_{i+1}=\left[q_i+\frac{\eta r_i}{\sigma_q}
(\tilde\psi_i-l-\mathcal P'(q_i))\right]_+ .
\end{equation}
Here $\hat F_r,\hat F_q$ are the last two components of~\eqref{eq:operator}. Increasing
$r$ with $p$ fixed preserves feasibility since $0\in E$, proving the first
property by closest projection. No upper clipping is needed in the second because
the pre-projection scalar map with the other inputs fixed is increasing in
$q$ because $\eta (B_*+1)(1+m_p^2H_c)\le\sigma_q$ by~\eqref{eq:scales}, and its value
at 2 is at most 2. Also $\|x_{i+1}-x_i\|_s\le\eta\sqrt{V_s}$.

For precision, let $D_i=\|x_i-x^*\|_s^2$. Nonexpansiveness,~\eqref{eq:strong} and
expansion give before exit
\[
D_{i+1}\le(1-2\omega\eta)D_i+\eta^2 V_s+\eta\,\text{tiny}+Z_i,
\]
where $Z_i$ is centered given the past, of magnitude at most
$C B_*\eta\sqrt{V_s}$. At any possible first exit, iterating with
geometric weights gives deterministic part at most
$B_*^2/16+\eta V_s/(2\omega)+\text{tiny}<B_*^2/8$, whereas at exit
$D_i>9B_*^2/16$. The weighted stopped centered terms have sum of squared
bounds $O(B_*^2\eta V_s/\omega)$. The bounded tail estimate and a union
bound give tiny exit probability. Taking expectations with the survival
indicator (drop the nonnegative square on exits) yields final mean square
on survival at most $e^{-2L^2}D_0+\eta V_s/(2\omega)+\text{tiny}$.
Thus a level output $v_j$ has $\EE |v_j-v|^2\le2^{-j}$ for large $C_0$.

\paragraph{Cost of a run.} A bound by the number of plays alone loses $1/h$.
Here are details showing expected cost at most $C n_j h L$.
Write $N\le n_j$ for the number of executed steps. By convexity at zero,
$\psi(w)-\nabla\psi(w)\cdot w\le\psi(0)\le l$. Thus
$\EE_i\hat F_{r,i}\le\omega r_i+b+\text{tiny}-\mathcal P(q_i)$.
Summing~\eqref{eq:radial} in expectation up to $N$ gives
\[
\EE \sum_{i<N}\mathcal P(q_i)\le C n_j+(B_*+2)/\eta\le C' n_j.
\]
Consequently $\EE \sum_{i<N}\mathcal P'(q_i)\le C m_p n_j$ since
$q^{m_p-1}\le1+q^{m_p}$. From the second part of~\eqref{eq:radial},
\[
\sum_{i<N}(\tilde\psi_i-l-\mathcal P'(q_i))
\le\frac{\sigma_q}{\eta}\sum_{i<N}\frac{q_{i+1}-q_i}{r_i} .
\]
Summation by parts gives the pathwise identity
\[
 \sum_{i<N}\frac{q_{i+1}-q_i}{r_i}
 =\frac{2}{r_0}-\frac{2-q_N}{r_N}
 +\sum_{i<N}(2-q_{i+1})\left(\frac1{r_{i+1}}-\frac1{r_i}\right).
\]
The terminal contribution is nonpositive and $2-q_{i+1}\ge0$.
For $z=\eta\hat F_{r,i}$,~\eqref{eq:radial} implies
$1/r_{i+1}-1/r_i\le z/r_i^2+z^2/r_0^3$: expand at $r_i-z$ if it is at
least $r_0$, otherwise use the same bound at $z=r_i-r_0$ and monotonicity
for larger $z$. In the linear term replace $q_{i+1}$ by $q_i$, at cost
at most $\eta^2 |\hat F_{q,i}\hat F_{r,i}|/(\sigma_q r_0^2)$ per step.
After multiplication by $\sigma_q/\eta$ the expected upper bound is at most
\[
\frac{2\sigma_q}{\eta r_0}+C n_j\left(
\sigma_q/r_0^2+\eta\sigma_q V_s/r_0^3+
\eta\sqrt{\sigma_q} V_s/r_0^2\right).
\]
In the last term the crude $V_s$ would give an unnecessary $\sqrt K$.
Equations~\eqref{eq:readbounds} and~\eqref{eq:operator} give the sharper bounds
$|\hat F_{q,i}|\le C L^5/h$, $|\hat F_{r,i}|\le C L^5(1+RK)/h$.
The last term in parentheses is therefore replaceable by
$C\eta K^2 L^{10}(1+RK)/h^2=O(2^{-j}L^{-76})$ since $K\le2\sqrt d L^6$
and $\eta=2^{-j}h^2/(d^2L^{104})$.
All remaining terms are $O(n_j)$ in total. Stopping is predictable before
each read, so taking conditional means is valid. Each executed read costs
in expectation at most $h\psi(w_i)+f_r-f_0+\delta$. Replacing $\psi$ by
the conditional mean of $\tilde\psi$ costs a tiny error. This proves the
claimed run cost.

\paragraph{Randomized levels.}
We adapt the finite correction of~\cite{MS}, a form of randomized
telescoping in the tradition of McLeish~\cite{McLeish} and Rhee and
Glynn~\cite[Section~2]{RG}. The estimator targets a finite level. Put $j_0=\lceil\log_2(K L^4)\rceil$,
$j_1=2j_0+2$. Independently choose $j_0<j\le j_1$ with probability
$p_j$ proportional to $2^{-(j-j_0)}$, and return
\[
v_{j_0}+\frac{v_j-v'_{j-1}}{p_j}
\]
projected onto the radius-5000 ball. Use fresh runs for all three terms.
Conditional on the filter input and chosen levels, every fresh run at a
given level has the same law, even after a random number of plays.
This uses the restart argument of Section~\ref{sec:stages} with the
stationary internal kernel given $\mathcal G_t$. The full law matters
because the procedure is nonlinear.
Thus before projection the mean telescopes to
$\EE v_{j_0}+\sum_{j=j_0+1}^{j_1}(\EE v_j-\EE v_{j-1})=\EE v_{j_1}$.
Its bias is at most $2^{-j_1/2}$. Its second moment about $v$ is at most
$C(1+j_1)2^{-j_0}$ by the level bounds and $1/p_j\le2^{j-j_0}$. Projection
does not increase this second moment and changes the mean by at most the
pre-projection second moment divided by 1000 by~\eqref{eq:normfilter}. This gives~\eqref{eq:estimate} since
$(1+j_1)/L^4=o(1)$. Expected steps are at most
$C L^6 V_s(1+j_1)2^{j_0}=\widetilde O(Kd R^2/h^2)$, proving the price
using the run cost. Even the longest run has polynomial length. This
argument uses neither noiseless function access nor knowledge of the law.

\section{Acceleration and the cost of a stage}\label{sec:loop}

Given the frame and reference, repeat steps 1--3 for $t=0,\ldots,N-1$.
Start with $z_0=0$ and $\xi_0$ as in Section~\ref{sec:set}. Use weights
$A_0=K^2$, $a=K/4$, $A_{t+1}=A_t+a$ for $N=400K$ iterations, so
$A_N=101K^2$. The scalar $A_t$ here is unrelated to the frame matrices.

\begin{enumerate}
\item Put $y=(A_t\xi_t+a z_t)/A_{t+1}$ and $U=\operatorname{span}(z_t)$.
\item Obtain $a_y$ from~\eqref{eq:iterate}. If $|a_y|>1000$, terminate with failure.
\item Use Section~\ref{sec:filter} with input $a_y,U$ to obtain $\hat v$, and set
   $\xi_{t+1}=y+\hat v/2$, $z_{t+1}=\operatorname{proj}_{K B}(z_t+a\hat v)$.
\item On completion run the final averaging procedure of Section~\ref{sec:samplerprice} at
   $\xi_N$. On failure return $c$.
\end{enumerate}

All procedures default to failure if observable prerequisites fail
(for example $P_{1/2}(0)>1$, $|f_r|>3$, or a frame stop). Enforce the displayed deterministic iteration caps on every history.
They require no test of the unknown quality of a frame or reference. In
particular estimates always use $[0,1]$ reads at points inside the ball.
Known sets and projections require no unknown parameter: for example $E$
is defined by the known radial penalty. To clarify measurability, Gaussian
integrals are measurable by parameter integration. When using the cone or
tangent supremum one can require $P_{1/2}(0)<1$ and $P_{1/\kappa}(0)<1$
(strict on good frames), and otherwise report failure. The sets then have
dense rational interior points by contraction toward a strict point. Take
countable suprema or approximate minimizers with the first qualifying
rational point, passing to the unique projection or regularized minimizer
by strong convexity. Known smooth gradients can be obtained by difference
quotient limits. Thus this describes measurable decision rules.

\subsection{Potential and deterministic bounds}
Fix a good frame and reference. For live paths let
\begin{equation}\label{eq:potential}
\mathcal V_t=A_t J(\xi_t)+\tfrac12|z_t-u|^2+
\tfrac{K^2}{64}\sum_{i<t}|\hat v_i|^2 .
\end{equation}
Assign the constant value $A_N$ to the potential at and after failure
(starting at the next state). The last nonnegative term pays for possible
motion before a large-force abort. Deterministically on live paths,
\[
|\xi_t|\le K+\tfrac12\sum_{i<t}|\hat v_i|,\qquad
|y-\xi_t|\le (K+|\xi_t|)/(4K).
\]
Thus $|y|,|\xi_t|=O(K)$ by clipping. The smooth inequality~\eqref{eq:free} and
\eqref{eq:start} imply $J(\xi_t),J(y)=O(K^2)$ and also $J(y)\le2J(\xi_t)+C$ since
$|y-\xi_t|=O(1)$. If $\mathcal V_t<A_N$, the sum of step squares is below
$64\cdot101$, so Cauchy--Schwarz gives
$|y-\xi_t|\le1/2+(5/2)\sqrt{64\cdot101}/\sqrt K<203$.
Then $J(y)\le2\cdot101+203^2$ and $|g_y|\le\sqrt{2J(y)}<300$.
Thus under~\eqref{eq:force} an abort cannot increase the potential.

For a step without abort abbreviate $A_+=A_{t+1}$, $g=g_y$, $z=z_t$.
Convexity at $y$ toward $\xi_t,u$ implies
$A_+J(y)\le A_t J(\xi_t)+a J(u)+a g\cdot(u-z)$.
Use~\eqref{eq:free} for $y+\hat v/2$ and expand the dual squared distance before
projection. Since $A_+/8+a^2/2+K^2/64\le A_+/4$, the result is
\begin{equation}\label{eq:drift}
\mathcal V_{t+1}-\mathcal V_t\le aJ(u)+a(g-\hat v)\cdot(u-z)
-\tfrac{A_+}2 g\cdot\hat v+\tfrac{A_+}4 |\hat v|^2 .
\end{equation}
\paragraph{Exceptional paths.}
The two pathwise bounds we use, including when the force estimate is bad, are
\begin{equation}\label{eq:exception}
 0\le\mathcal V_t\le C K^4,\qquad
 (\mathcal V_{t+1}-\mathcal V_t)_+\le C K^3 .
\end{equation}
Indeed $A_t\le101K^2$ multiplies a possibly order-$K^2$ value of
$J(\xi_t)$. The dual term is at most $2K^2$, and the accumulated charge
is at most $K^2(400K)5000^2/64$. For the \emph{increment}, use the
deterministic inequality~\eqref{eq:drift}: $|g|\le\sqrt{2J(y)}=O(K)$,
$|u-z|\le2K$, $a=K/4$ and $|\hat v|\le5000$. The positive part of each
term on its right is $O(K^3)$ or smaller. A reset increases the potential
by at most $A_N$, and subsequent increments are zero. In particular one
must distinguish the size of the weighted objective from its one-step
increase.

\subsection{Conditional drift and stage cost}
Fix the live history through the choice of $y,U$ and then condition on a
sampler output satisfying~\eqref{eq:force}. Here $|g|\le1001$ if
not aborted. For the exact filter $v$,~\eqref{eq:lead} at $u/2$ and
$(a_y-v)\perp z$ give
$(g-v)\cdot(u-z)\le4\cdot10^{-6}+3\varepsilon$ by~\eqref{eq:force}.
By~\eqref{eq:alignment} the last two terms with $v$ are at most
$A_+(5+M_a)\varepsilon/(2K)$, even after dropping a negative square.
Using~\eqref{eq:estimate} instead increases the conditional upper bound by at most
\[
2a\varepsilon+\frac{A_+\varepsilon}{K}
\left(1001/2+4000/2+1/4\right).
\]
Together these errors are less than $10^{-4}K$. The bound on $J(y)$
ensures the sampler estimate applies after \emph{any} live history. The
conditional probability of violating~\eqref{eq:force} is at most
$e^{-\Omega(L)}$. By~\eqref{eq:exception} its contribution to the upper
drift is at most $C K^3 e^{-\Omega(L)}=o(K)$. Even the coarser
$C K^4 e^{-\Omega(L)}$ suffices by Section~\ref{sec:stages}.
Integrating first over the filter and then the sampler therefore gives,
also for already terminated paths,
\[
\EE \mathcal V_{t+1}\le\EE \mathcal V_t+aJ(u)+2\cdot10^{-4}K.
\]
The expectations here condition only on a good frame and reference, not
on future sampler events. By~\eqref{eq:start} the initial potential
is $A_0J(\xi_0)+|u|^2/2\le1.51K^2$, so
$\EE \mathcal V_t\le(1.51+.1+.08)K^2$ throughout. This gives
$\EE [\mathbf{1}_{\rm live}J(y)]\le C$ at every sampler and
\[
\PP(\text{abort})+\EE [\mathbf{1}_{\rm complete}J(\xi_N)]
\le 1.69/101<.017 .
\]
By Section~\ref{sec:samplerprice} the conditional expected output cost is below $.03G$,
including the warm point on abort. Markov's inequality and the exceptional
frame/reference probability give the required success probability. Because
the exceptional preliminary events have probability $e^{-\Omega(L)}$ and
even the worst number of plays is polynomial in $L,d/G$, they contribute
at most 1 to expected cost for sufficiently large $C_0$. The three main
expected costs, including the final sampler, sum to
\begin{equation}\label{eq:cost}
\widetilde O\left(\frac{d^3}{h}+\frac{K d R^2\kappa^2}{G}
+\frac{K^2 d R^2}{h}\right)
=\widetilde O(d^{17/6}/G).
\end{equation}
Indeed the powers of $d$ are $3-1/6$, $1/2+1+1+1/3$, and
$1+1+1-1/6$. The hidden logarithmic powers can be large: for example,
$n_s=O(dR^2\kappa^2 L^{202}/G^2)$, with $O(L^6)$ reads per step and
$O(\sqrt d L^6)$ fine chains. Thus the stage estimate allows $L^{214}$
in their cost before repetition. The resulting crossover may be extremely large.
The output cost on a bad preliminary event is bounded by
one and its probability is at most $G$. This proves Lemma~\ref{lem:stage}.
The point of the two scales is
that the large number of projection-like operations can use the more
expensive points of level $h$ with many fewer samples, while the actual
force estimates only pay level $G$ on average.

\section{From one stage to expected pseudo-regret}\label{sec:pseudoregret}

For $T\ge2$ start at zero with $G=1$. While $G>d^{17/12}/\sqrt T$, run
$\lceil C\log(2T)\rceil$ fresh stages from the same warm point. Estimate
each returned point's mean to within $G/16$ by $\lceil C'\log(2T)/G^2\rceil$
fresh plays there and keep the smallest estimate. Set $G\leftarrow3G/4$.
After the last level play the kept point for the remaining rounds.
Interrupt any procedure when the horizon ends. For analysis we can extend
the internal kernel beyond $T$ because a full stage need not fit. In this
untruncated run conditional on a correct warm start, the chance all trials fail is at
most $(1/3)^{\lceil C\log(2T)\rceil}$. The bounded tail bound gives error
probability at most $(2T)^{-6}$ per validation for sufficiently large $C'$.
Taking constants large, the probability of any first failed transition is
$O(T^{-2})$ by a union bound, since $G/2+2G/16<3G/4$.

For validation \emph{cost}, a constant success probability by itself is not
enough. The construction also has expected output cost $O(G)$ on a warm
input: Section~\ref{sec:loop} gives this on the good preliminary event, and its complement
costs at most $e^{-\Omega(L)}\le G$. The large-scale stage has the same
property. Thus validation adds only $O(\log^2(2T)/G)$ in expectation per
level. Up to the first failed transition, include the full stage costs
whenever its input is good, using conditional expectation before that level.
Nonnegative costs make truncation harmless. After failure pay at most
$T$ times its probability. Summing~\eqref{eq:cost} and validation over the geometric
scales, with $L=O(\log(2dT))$, and adding final exploitation cost at most
$T d^{17/12}/\sqrt T$, proves Theorem~\ref{thm:stoch} for pseudo-regret.
If the loop is empty or $T=1$, the trivial cost $T$ suffices.

\section{From the mean to the realized comparator}\label{sec:realized}

For i.i.d. loss fields $f_t$, independence gives
$\EE[f_t(Y_t)\mid\mathcal G_t]=f(Y_t)$. Thus
\[
 \EE R_T=\EE\sum_{t=1}^T(f(Y_t)-f_*)
       +\left(Tf_*-\EE\inf_{x\in B}\sum_{t=1}^T f_t(x)\right).
\]
The parenthesis is nonnegative since the expected infimum is at most
the infimum of expectations. To bound it for $T\ge2$, shrink $B$ to
$(1-1/T)B$, increasing the infimum of the sum by at most 1 by convexity.
Every loss restricted there is $T$-Lipschitz by the chord argument. A
$T^{-2}$-net of the smaller ball adds at most 1 to the infimum, and has
cardinality $M\le(1+2T^2)^d$. For each net point the sum of centered
differences $\sum(f(x)-f_t(x))$ has mgf at most $e^{Ts^2/2}$ at $s$.
Bounding the exponential of the maximum by the sum and optimizing $s>0$
gives an expected maximum at most $\sqrt{2T\log M}$. Therefore the extra
term is at most $2+\sqrt{2T\log M}$, absorbed in~\eqref{eq:stoch}.
The independent fields at fixed net points are essential to this argument.
A scalar conditional mean alone supplies no such comparison. This proves
Theorem~\ref{thm:stoch}.

\paragraph{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, formulated the cross-domain mathematical transfers and proof strategy, reviewed the manuscript, and take full responsibility for its content. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript preparation and editing.

\end{document}